\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.2in,textheight=8.9in,
  hcentering,top=1.05in,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,booktabs,array,tabularx}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage{lmodern}
\AtBeginDocument{}
\usepackage[hidelinks,unicode]{hyperref}

\hypersetup{
  pdftitle={Unbounded-Depth Adaptive HIBE with Coherent Quantum CCA2 Decryption from Plain Decision-LWE},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Hierarchical identity-based encryption, plain decision-LWE, unbounded depth, coherent quantum CCA2}
}

\AddToHook{env/lemma/begin}{\interlinepenalty=10000}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Zq}{\mathbb{Z}_q}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\negl}{\operatorname{negl}}
\newcommand{\Setup}{\mathsf{Setup}}
\newcommand{\Prove}{\mathsf{Prove}}
\newcommand{\Open}{\mathsf{Open}}
\newcommand{\Dec}{\operatorname{Dec}}
\newcommand{\Key}{\operatorname{Key}}
\newcommand{\code}{\operatorname{code}}
\newcommand{\LocalKey}{\operatorname{LocalKey}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\mpk}{\mathsf{mpk}}
\newcommand{\msk}{\mathsf{msk}}
\newcommand{\payload}{\mathsf{payload}}
\newcommand{\sig}{\mathrm{sig}}
\newcommand{\concat}{\mathbin{\Vert}}

\title{\vspace{-1.8em}\large\bfseries Unbounded-Depth Adaptive HIBE with Coherent Quantum CCA2\\[3pt]
Decryption from Plain Decision-LWE}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}} \and Peiwei Wu}
\date{2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
Publishing lattice matrices by level fixes the maximum depth of a hierarchy at setup, and sizing a proof reference string for the whole path can impose the same limit. From plain decision-LWE alone we construct standard-model hierarchical identity-based encryption (HIBE) with unbounded-depth setup $\Setup(1^\lambda)$ and adaptive $\mathrm{IND}$-$\mathrm{ID}$-$\mathrm{qCCA2}$ security under coherent decryption queries. Our parallel extension repeats the core per bit, so message length and depth contribute multiplicatively rather than additively.

Goyal, Koppula, and Rajasree (CRYPTO~2025) obtain classical adaptive CPA security at unbounded depth from selective IBE. Here the challenge and key releases remain classical, but a quantum adversary can query decryption on superpositions of identities and ciphertexts of different lengths. At every depth we use $n = \max(2^{20}, \lambda)$, $k = 4096\lceil\log_2 n\rceil$, $q = 2^k$, and Gaussian width $\sigma = n$ ($q/\sigma = O(n^{4095})$). Each master key has length $\poly(\lambda)$, whereas user keys and bit ciphertexts have length $(d+1)\poly(\lambda)$ at bit depth $d$.

Key generation and delegation are deterministic and stateless. Passing exact label bits between levels gives perfect correctness at every finite depth on every bounded tape. To handle quantum memory across key releases, we use polar isometries to move between marked simulations of the seed tree. Wire commitments link local gate proofs under one fixed reference string. Once we filter the challenge tag at computational cost, simultaneous statistical soundness gives exact equality of the two filtered decryption unitaries on good setups. This existence result has large polynomial overhead.
\end{abstract}

\begingroup
\small
\setlength{\parskip}{0pt}
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup
\clearpage

\section{Introduction, Main Theorem, and Security Experiment}\label{sec:intro}

One more delegation should cost the parent a local computation, not a new setup. In lattice HIBE with matrices per level~\cite{ABB10e,ABB10c}, that level must already exist. Garbled paths support selective HIBE~\cite{DG17} and classical adaptive HIBE~\cite{GKR25}. The classical tree argument~\cite{HKK23} uses rewinding. Here a caller can retain entanglement across key releases and query a depth-$d$ ciphertext in superposition with one at depth greater than $d$. We allow this access in both phases of $\mathrm{qCCA2}$.

\begin{theorem}[Main Theorem]\label{thm:main}
Under the plain decision-LWE assumption of Section~\ref{sec:assumption-game}, with explicit depth-independent parameters $n = \max(2^{20}, \lambda)$, $k = 4096\lceil\log_2 n\rceil$, $q = 2^k$, and $\sigma = n$, there exists a standard-model bit HIBE scheme with setup $\Setup(1^\lambda)$, deterministic stateless key generation and delegation given the master seed, pointwise perfect correctness for every finite path and every bounded sampling tape, and adaptive $\mathrm{IND\text{-}ID\text{-}qCCA2}$ security against quantum polynomial-time adversaries. The challenge, identities for key release, and released keys are classical, while both the identity and ciphertext inputs of the decryption oracle may be queried in arbitrary finite-width quantum superposition. Master public and secret key lengths are $\poly(\lambda)$, and user keys and ciphertexts at bit depth $d$ have length $(d+1)\poly(\lambda)$. The construction uses neither a random oracle nor a quantum random oracle, and $\Setup(1^\lambda)$ generates all public randomness itself.
\end{theorem}

The empty string names the root. With $h$ components of $\lambda$ bits there are $2^{\lambda h}$ addresses at bit depth $d=\lambda h$; operations then respect component boundaries.

\begin{table}[!ht]
\centering
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{1.35in}c>{\raggedright\arraybackslash}p{0.82in}>{\raggedright\arraybackslash}p{0.88in}>{\raggedright\arraybackslash}p{0.92in}>{\raggedright\arraybackslash}X@{}}
\toprule
Scheme (bit depth $d$) & Setup & Master keys & User key & Ciphertext & Security interface \& basis \\
\midrule
Goyal--Koppula--Rajasree \cite{GKR25}, full version, \S3.1, Cor.~3.12 & $1^\lambda$ & $\poly(\lambda)$ each & $(d+1)\poly(\lambda)$ & $(d+1)\poly(\lambda)$ & Classical adaptive CPA (Def.~2.9); generic from selective IBE \\
\addlinespace[4pt]
This work (\S\S\ref{sec:cpa-core}\kern.1em--\kern.1em\ref{sec:full-scheme}) & $1^\lambda$ & $\poly(\lambda)$ each & $(d+1)\poly(\lambda)$ & $(d+1)\poly(\lambda)$ (incl.\ proof) & Adaptive quantum caller, classical key releases, coherent $\mathrm{qCCA2}$; native single-assumption plain decision-LWE with explicit depth-independent $(n,q,\sigma)$ \\
\bottomrule
\end{tabularx}
\caption{Bit encryption at bit depth $d$. We include the root in the fixed term for both schemes. The comparison with Goyal, Koppula, and Rajasree~\cite{GKR25} concerns depth dependence, not the size of the polynomial factors.}
\label{tab:gkr-compare}
\end{table}

Table~\ref{tab:gkr-compare} compares the schemes for one bit. The full version of~\cite{GKR25} gives an additive ciphertext bound~\cite[\S3.1]{GKR25} of $(|m|+d)\poly(\lambda)$ for longer messages. We repeat the path for each bit. Their adaptive CPA result~\cite[Cor.~3.12]{GKR25} starts from selective IBE. We claim neither comparable constants nor anonymity.

One setup supports any polynomial depth chosen adaptively. The uniform algorithms run in time polynomial in their explicit inputs. Setup needs no bound on the caller's runtime, query count or statement lengths. The last point matters for double encryption: checking that both cores encrypt the same bit takes a circuit that grows with the path. Sizing the common reference string (CRS) for that circuit would fix the depth in advance.

Instead, adjacent garbled pieces share statistically binding commitments to the complete label pairs at their boundary. The verifier checks one gate at a time under the same CRS. Fresh prover coins at each gate help hide witnesses across adaptive statements. Soundness, in contrast, must hold at once for every path in a coherent query.

\subsection{Assumption, parameters, and security experiment}\label{sec:assumption-game}

Each node starts a new local lattice computation. We can therefore fix the same parameters at every depth:
\begin{equation}\label{eq:global-params}
  n = \max(2^{20}, \lambda), \qquad
  k = 4096\lceil\log_2 n\rceil, \qquad
  q = 2^k, \qquad
  \sigma = n, \qquad
  w = nk.
\end{equation}
Thus $n^{4096} \le q < (2n)^{4096}$ and $q/\sigma < 2^{4096} n^{4095} = O(n^{4095})$. The conservative exponents serve an existence proof. The dimensions, modulus and error law depend on $\lambda$ alone, independently of depth, query count and caller size.

\paragraph{Plain decision-LWE assumption.}
For every polynomial column count, uniform quantum polynomial-time algorithms cannot distinguish $(A, s^t A + e^t)$ from $(A, U)$ over $\Zq^{n \times \cdot} \times \Zq^{\cdot}$ with nonnegligible advantage. The matrix $A$ has $n$ rows and independent uniform entries in $\Zq$. Both $s \in \Zq^n$ and $U$ are independent uniform draws, independent of the matrix and errors. The coordinates of $e$ are independent integers with mass proportional to $\exp(-z^2/n^2)$. Our width convention differs by a factor of $\sqrt{\pi}$ from the $\exp(-\pi z^2/s^2)$ convention. The assumption uses ideal errors and ordinary classical samples. The algorithms use bounded fair coins. Adversaries and reductions are uniform quantum polynomial-time algorithms; any auxiliary state must be efficiently generated jointly with the instance given the public parameters, not supplied as advice.

\paragraph{Syntax and multi-bit extension.}
We abbreviate $\mathsf{KeyGen}(\mpk,\msk,x)$ by $\Key(x)$. Encryption takes the master public key, a finite address $x \in \{0,1\}^*$ and a bit $m \in \{0,1\}$. With the public key (optionally bundled), the holder of a key for $x$ can deterministically derive a key for $xy$ given the suffix $y$. We prove the bit case. For fixed polynomial message lengths, parallel cores share one aggregate consistency proof and one signature (Section~\ref{sec:depth-scaling}).

\paragraph{Adaptive $\mathrm{IND\text{-}ID\text{-}qCCA2}$ experiment.}
Given $\mpk$ from $\Setup(1^\lambda)$, the adversary may request classical keys adaptively before and after a single classical challenge $(x_*, m_0, m_1)$. It receives an encryption $c_*$ of $m_b$ under $x_*$ for uniform $b \in \{0,1\}$. A released address $x$ must not be a prefix of $x_*$. This forbids $x = x_*$ but allows strict descendants of $x_*$. The restriction applies retroactively to all earlier releases. Equivalently, the challenger can store and delegate keys under opaque handles, checking the prefix rule at release. Invalid handles and prohibited post-challenge releases return $\bot$. Since delegated and direct keys coincide bit for bit, computation can wait until release. An illegal challenge ends the game with a fixed outcome independent of $b$.

For example, a caller who has obtained only a child's key can still choose the parent as its challenge identity. Reversing the roles would let the caller derive the challenge key by delegation. This restriction concerns the release of keys, not which identities can appear in decryption queries. Both before and after the challenge the adversary has coherent access to the unitary
\begin{equation}\label{eq:dec-oracle}
  |x, c, z\rangle \longmapsto |x, c, z \oplus \code(\Dec(\Key(x), c))\rangle,
\end{equation}
using distinct two-bit encodings of $0, 1, \bot$. After the challenge, the exact decoded pair $(x_*, c_*)$ returns $\bot$. Malformed inputs always return $\bot$. At any finite width supplied by the caller, a string $s$ has just one encoding if it fits: $1^{|s|}0s$ followed by checked zero padding. The oracle compares the decoded pair with $(x_*, c_*)$ at every width. Keys, signatures and ciphertexts themselves omit register padding. Thus one query can span different lengths, but changing the width never restores access to $(x_*, c_*)$.

The probability of output $1$ must differ by a negligible amount in absolute value between $b = 0$ and $b = 1$, eventually less than every inverse polynomial in $\lambda$. A polynomial bounds each fixed caller's runtime and total query widths. Only the reductions use that bound, not the construction or its parsers.

\subsection{Proof architecture}\label{sec:proof-structure}

In the real experiment only the exact challenge pair is excluded after issuance. Our first change to decryption excludes an entire tag in both phases, at a computational cost. On good setups we can then switch the answering core exactly. Table~\ref{tab:cca-hybrids} separates this change from a change of plaintext. The separation lets us embed a CPA challenge in one core while retaining the other root seed. With that seed we answer a whole superposition locally, even on identities for which the CPA challenger would refuse to release a key.
\begin{itemize}
\item \emph{Adaptive CPA core (Sections~\ref{sec:tools}\kern.1em--\kern.1em\ref{sec:cpa-core}).} Guessing the whole challenge path can cost an exponential factor. We mark tree expansions instead. Direct and delegated keys agree on every finite path and tape.
\item \emph{Hiding (Section~\ref{sec:reusable-crs}).} For a fixed public string the same bound applies to every witness switch. We sum over adaptive classical proofs with fresh coins before averaging over the string.
\item \emph{Binding (Section~\ref{sec:path-proof}).} One setup event rules out accepting proofs for all false local statements. Since adjacent pieces refer to the very same commitments, their local assignments agree on every shared wire. Both cores of any accepted off-tag ciphertext must therefore encrypt the same bit, at every depth.
\item \emph{Tag filtering (Section~\ref{sec:full-scheme}).} Strong one-time security bounds the query mass on which filtering can matter. The real and filtered oracles need not agree as operators.
\end{itemize}

In the middle rows of the table the two challenge cores may encrypt different bits. Each gate relation offers an alternative witness: an opening of a setup commitment to the tag. The reduction arranges such an opening for the challenge tag. On good setups no other tag admits this alternative, and the filter excludes the challenge tag itself.

\begin{table}[!ht]
\centering
\small
\begin{tabular}{@{}cccc@{}}
\toprule
Hybrid & Core $0$ challenge & Core $1$ challenge & Filtered $\mathrm{qCCA2}$ answering core \\
\midrule
$H_1$ & $m_b$ & $m_b$ & Core $0$ \\
$H_2$ & $m_b$ & $m_b$ & Core $1$ \\
$H_3$ & $0$ & $m_b$ & Core $1$ \\
$H_4$ & $0$ & $m_b$ & Core $0$ \\
$H_5$ & $0$ & $0$ & Core $0$ \\
\bottomrule
\end{tabular}
\caption{After filtering, keep the escape proof fixed. Binding permits the answering-core switches; adaptive CPA permits each plaintext switch while the other core answers.}
\label{tab:cca-hybrids}
\end{table}

\noindent In the caption, ``fixed'' refers to the escape witness and the proving procedure, not necessarily to the proof bytes. Whenever the cores change, we prove the new statement and sign the resulting payload.

Extending the root by one bit inserts one edge piece. The rows trace the labels from terminal $T$ to selector $I$ in each core $a$. Both cores start from the same bit $m$:
\[
\begin{array}{ll}
 d=0: & T(m;r_0^a)\xrightarrow{L_0^a} I\longrightarrow U^a,\\[2pt]
 d=1: & T(m;r_1^a)\xrightarrow{L_1^a} E(b_1;r_0^a)\xrightarrow{L_0^a} I\longrightarrow U^a.
\end{array}
\]
Each arrow $L_j^a$ carries both labels for every input wire. The tapes $r_j^a$ and labels are hidden. Public parameters and public garblings are suppressed; the verifier derives the wiring from the path, as in~\eqref{eq:piece-eqs}.

\subsection{Positioning relative to prior work}\label{sec:positioning}

Numbered locators below refer to the cited full versions unless otherwise indicated.
\begin{itemize}
\item \emph{Classical HIBE.} The selective construction of D\"ottling and Garg~\cite{DG17} uses delegated seeds. In Goyal, Koppula, and Rajasree~\cite{GKR25} (\S2.5, Def.~2.9), storing and delegating indexed keys need not expose them. Here bitwise agreement of direct and delegated keys makes deferred computation immediate.
\item \emph{Depth-bounded lattices.} Agrawal, Boneh, and Boyen~\cite{ABB10e} (full version, \S\S8.2--8.4, Thm.~33) publish $A_0,\ldots,A_D,B,u$ for maximum depth $D$. Their fixed-dimensional delegation scheme~\cite{ABB10c} (\S5) still samples two matrices per binary level. We restart a local lattice at each node.
\item \emph{Adaptive trees.} Hofheinz, Kastner, and Klein~\cite{HKK23} (\S4, Thm.~1) give a polynomial reduction for classical prefix-constrained GGM at prescribed polynomial depth. The variable-length extension appears in~\cite{GKR25} (Rem.~2.2, App.~A). Our caller retains quantum memory across classical releases; the polar maps in Section~\ref{sec:seed-tree} are related to~\cite{GSLW19,LMR20,QR21}.
\item \emph{Reusable proofs.} Groth, Ostrovsky, and Sahai~\cite{GOS06} (\S4.2) encrypt wire bits and check NAND gates locally. Waters~\cite{Wat24} constructs an LWE hidden-bits generator with a subexponential modulus-to-noise ratio. Waters, Wee, and Wu~\cite{WWW25} (\S5, Cor.~5.19, 5.20; App.~A) obtain a polynomial ratio and an $\ell\poly(\lambda,\log\ell)$ generator CRS, and give a multi-theorem result. We use a larger shared-shift CRS for one fixed gate relation and prove the two reuse bounds directly.
\item \emph{Chosen ciphertexts.} Boneh and Zhandry~\cite{BZ13} (Def.~4.6) separate classical challenges from coherent decryption. Alamati and Maram~\cite{AM24} (Def.~2.2) give the single-challenge PKE game. Naor and Yung~\cite{NY90} use double encryption with consistency proofs for a pre-challenge attack. Multiple noninteractive proofs on one string~\cite{FLS99} are a separate precedent. Canetti, Halevi, and Katz~\cite{CHK04} use one-time verification-key tags for adaptive classical CCA, and Boneh, Canetti, Halevi, and Katz~\cite{BCHK07} (\S6) extend the tag compiler to classical adaptive HIBE-CCA2. Unlike the quantum Naor--Yung construction of~\cite{ACEMV23}, we require no quantum simulator oracle.
\end{itemize}

\section{Elementary Tools and Finite Algorithms}\label{sec:tools}

Two kinds of error enter the proof. Statistical distance controls the change of experiment; the support of the finite sampler controls correctness on every tape. We write $U$ for a fresh uniform variable of the indicated type, $t$ for transpose, and $\|\cdot\|$ for the Euclidean or induced operator norm. Matrix entries used in integer arithmetic have fixed representatives: $\{0, \dots, q-1\}$ for binary digit decomposition and the centered interval $[-q/2, q/2)$ for circular distance. Symbols for local matrix dimensions in Sections~\ref{sec:tools}, \ref{sec:local-ibe}, and~\ref{sec:reusable-crs} are local to those constructions; in path and length formulas, $d$ always denotes bit depth. Since $4096\lceil\log_2 n\rceil \le n$ at $n = 2^{20}$ and the right-hand side doubles across each dyadic interval, we always have $k \le n$ and hence $w = nk \le n^2$.

\paragraph{Statistical, quantum, and uniform-reduction accounting.}
The total variation distance $\Delta(X, Y)$ between classical distributions is half the $\ell_1$ norm of their probability difference. Matching common masses yields a coupling whose disagreement probability equals $\Delta(X,Y)$, so any subsequent postprocessing---including quantum processing of classical inputs---changes any event probability by at most $\Delta(X,Y)$, and successive changes add by the triangle inequality. For normalized pure quantum states $u, v$, any measurement effect $0 \preceq F \preceq I$ satisfies $|\langle u, Fu\rangle - \langle v, Fv\rangle| \le 2\|u - v\|$ by expanding the difference of quadratic forms. Retaining purifications extends this bound to general channels with discarded registers.

In a purified simulation we retain all work registers, copy classical messages to private basis records and allocate fresh ancillas for coins and measurement outcomes. Tracing out the orthogonal records removes cross terms and recovers the classical interaction exactly. Classical Boolean gates are realized reversibly via $\mathrm{XOR}$, $\mathrm{CNOT}$, and Toffoli gates and uncomputed in reverse order, so any deterministic classical function implements a clean $\mathrm{XOR}$ oracle. Any fixed polynomial-time computation admits a polynomial-size circuit by encoding tape, head, and state per step and unrolling the time bound; when a reduction constructs a caller circuit from its description, it also knows the inverse of that retained simulation.

Our fixed finite gate set contains reversible Boolean gates, Hadamard, phase flip, their adjoints and controlled variants. We compute multi-bit controls into clean ancillas and uncompute them. We reverse the gates on all retained registers, not a measurement channel. The circuit includes classical aborts and validity checks. Padding times and register widths to polynomial bounds for a fixed caller gives a polynomial bound $D_A$ on bit path lengths, including concatenations through handles. Only the reduction uses $D_A$.

For a polynomial hybrid chain with an inverse-polynomial signed gap, a uniform distinguisher samples one edge and returns its test bit. We pad to a power of two with identical endpoints and complement the bit on reversed edges. A restricted test returns $0$ on excluded branches \emph{before} any complementation; these branches then have the same fixed output in both experiments. The telescope also gives the standard replacement rule for independent samples given common public parameters when remaining samples are locally generable. Sampling uniformly from a non-dyadic integer range uses bounded rejection from the next power of two with $n$ attempts and a fixed fallback, within statistical distance $2^{-n}$ of uniform. Reductions below may use a fixed inverse-polynomial precision derived from a putative nonnegligible advantage (which exceeds $n^{-a}$ infinitely often for some constant $a$). Duplicating edges before padding realizes polynomial slot-guessing weights. With constantly many primitive types, a nonnegligible signed sum after statistical errors implies nonnegligible advantage for one type on an infinite subsequence. This argument requires no advice about slots, depths, gates or samples.

\subsection{Short coset sampling and explicit gadget kernel bases}\label{sec:short-cosets}

Let $b_1, \dots, b_d$ be an ordered basis of a full-rank integer lattice, and let $b_1^*, \dots, b_d^*$ be its Gram--Schmidt orthogonalization. To sample from a lattice translate, choose integer coefficients in reverse order $j = d, \dots, 1$: given the current partial sum $r$ (initialized to the translate representative), sample $z \in \Z$ with probability mass proportional to
\[
  \exp\!\bigl(-(z - c)^2 / a^2\bigr), \qquad
  c = -\frac{\langle r, b_j^*\rangle}{\|b_j^*\|^2}, \qquad
  a = \frac{S}{\|b_j^*\|},
\]
and replace $r$ by $r + z b_j$.

\begin{lemma}[Short coset sampling]\label{lem:short-coset}
Suppose $a = S/\|b_j^*\| \ge n^2$ for all $j = 1, \dots, d$, where $d = \poly(n)$. Then the reverse-order discrete Gaussian sampler produces a distribution within negligible statistical distance of mass proportional to $\exp(-\|x\|^2/S^2)$ on the translate, with normalizing mass within negligible relative error of
\[
  \prod_{j=1}^d \left(\frac{S}{\|b_j^*\|} \int_{\R} e^{-u^2}\,du\right).
\]
In particular, whenever the doubled basis $2b_1, \dots, 2b_d$ also satisfies $S/(2\|b_j^*\|) \ge n^2$, the sampled lattice point reduced modulo twice the lattice is within negligible statistical distance of uniform over its $2^d$ cosets.
\end{lemma}

\begin{proof}
We need a normalization estimate uniform in the center. For $f(x) = \exp(-x^2/a^2)$ and any integer $r \ge 1$, the difference between the shifted integer sum $\sum_{z \in \Z} f(z - c)$ and $\int_{\R} f(x)\,dx$ is bounded in absolute value by $2^r \int_{\R} |f^{(r)}(x)|\,dx$. Indeed, integrating $f'$ against the shifted periodic sawtooth $x - \lfloor x \rfloor - 1/2$ over consecutive unit intervals yields the sum minus the integral; every zero-mean $1$-periodic function admits a $1$-periodic antiderivative of supremum norm at most twice its own supremum norm (after subtracting its mean), so $r$-fold integration by parts yields the bound as all boundary terms at $\pm\infty$ vanish.

For $g(u) = e^{-u^2}$, write $g^{(r)}(u) = P_r(u) g(u)$, where $P_0 = 1$ and $P_{r+1} = P_r' - 2u P_r$, so $P_r$ has degree $r$ and leading coefficient $(-2)^r$. Integrating $\int_{\R} P_r g^{(r)}$ by parts $r$ times yields $\int_{\R} P_r^2 g = 2^r r! \int_{\R} g$. By Cauchy--Schwarz and rescaling $u = x/a$, the relative error between the shifted sum and the integral is at most $(2\sqrt{2r}/a)^r$. Setting $r = n$ makes this negligible because $a \ge n^2$. By orthogonality of $\{b_j^*\}$, the scalar exponents sum to $-\|x\|^2/S^2$, so the weights multiply to $\exp(-\|x\|^2/S^2)$. All denominators lie within the same relative bounds independent of later choices. Summing over all lattice points establishes both claims. Applying the mass estimate on every translate of the doubled lattice proves near-uniformity modulo twice the lattice.
\end{proof}

\subsubsection*{Bounded finite-precision implementation}
At each reverse step keep $|z-c|\le na$, rounding the endpoints outward by at most one integer. On each side, bound the first omitted term by $e^{-n^2}$ and the rest by the integral from distance $na$. With $u=|z-c|/a$, the discarded unnormalized mass satisfies
\[
  \mathrm{tail} \le 2\exp(-n^2) + 2a\int_n^\infty \exp(-u^2)\,du
    \le (2 + a/n)\exp(-n^2),
\]
since $u/n\ge1$ in the integral. This is negligible for polynomial $a$; the nearest integer alone has weight at least $1/2$. Outward rounding gives $|z-c|\le na+1\le2na$. By orthogonality every output vector deterministically satisfies $\|x\| \le 2nS\sqrt{d}$. For all bases used in this paper, $S$ and $\|b_j^*\|^{-1}$ are polynomial in $n$. Gram--Schmidt squared norms and centers are rational, and interval endpoints are found by binary search using squared rational comparisons. Projection systems have invertible Gram matrices; solving them by fraction-free or reduced-fraction rational elimination computes each intermediate entry as a ratio of minors of polynomial bit length (bounded via the $d!$-term determinant expansion), so every partial sum and center retains polynomial bit length and polynomial runtime.

To tabulate a finite discrete Gaussian of $N$ entries, evaluate each exponential weight $\exp(-x)$ on $0 \le x \le X = (n+1)^2$ to absolute error $2^{-P}$ via its degree-$(j-1)$ Taylor polynomial with even $j \ge 8(X+P+1)^2$ (since $X^j/j! \le X^j / (j/2)^{j/2}$), clamp negative approximations to zero, and normalize. Choosing $P = 4n + 4\lceil\log_2(N+2)\rceil$ guarantees at least one entry of true weight at least $1/2$, bounding total approximation error by $N 2^{-P}$ and normalization distortion by twice that divided by the true total mass. Partitioning $[0,1)$ by cumulative rational weights and sampling with a $P$-bit uniform fraction incurs at most $2^{-P}$ per boundary, and outward rounding guarantees nonempty integer intervals with zero invalid preimages. Individual LWE errors are sampled identically on $[-n^2, n^2]$ with width $a = n$ and center $0$; the same tail estimate gives $3\exp(-n^2)$. This supplies both negligible distance from the ideal law for security hybrids and deterministic worst-case norm bounds for perfect correctness.

\paragraph{Explicit gadget kernel basis.}
Let $G_r = I_r \otimes (1, 2, \dots, 2^{k-1}) \in \Zq^{r \times rk}$, and let $D(v)$ denote the vector of little-endian binary digits of $v \in \Zq^r$ (applied columnwise to matrices), so $G_r D(v) \equiv v \pmod q$. Suppose $F \in \Zq^{r \times d}$ admits an integer matrix $T \in \Z^{d \times rk}$ with $FT \equiv G_r \pmod q$ such that the columns of $T$ form a signed identity matrix on $rk$ distinct pivot rows and have entries in $\{-1, 0, 1\}$ elsewhere. Completing $T$ with the coordinate columns $E$ on the $d - rk$ nonpivot rows gives a unimodular integer change of basis $[T \mid E]$ (inverted by first reading the pivot coordinates). In these coordinates, the $q$-ary kernel $\ker_q F = \{x \in \Z^d : Fx \equiv 0 \pmod q\}$ has basis
\begin{equation}\label{eq:gadget-basis}
  \begin{pmatrix} H & -D(FE) \\ 0 & I \end{pmatrix},
  \qquad
  H = \diag(H_k, \dots, H_k),
\end{equation}
where each $k \times k$ block $H_k$ has columns $2e_i - e_{i+1}$ for $1 \le i < k$ and $2e_k$ for $i = k$. Indeed, subtracting the right block reduces any kernel element to the gadget kernel $G_r y \equiv 0 \pmod{2^k}$, where successively eliminating the lowest even coordinate and halving proves that $H_k$ generates $\ker_{2^k}(1, 2, \dots, 2^{k-1})$. A translate for syndrome $v \in \Zq^r$ starts at $T D(v)$.

Back in the original coordinates, the column norms of $TH$ are bounded by $3\sqrt{d}$ and those of $E - T D(FE)$ by $1 + d\sqrt{d}$. Thus $4d^2$ bounds the norm of every basis column. Both $H_k$ and its inverse are lower triangular; the inverse has entries bounded by $1$ (by successive halving), and the other two inverse factors have entries bounded by $O(d)$, so the inverse basis has polynomial norm. Since the row of the inverse dual to column $j$ has inner product $1$ with $b_j^*$, each $\|b_j^*\|$ is bounded below by an inverse polynomial. Doubling the basis for $2\ker_q F$ merely doubles the column norm bound to $8d^2$. The same bounds apply when pivots occupy a subset of column blocks.

\subsection{Extraction with bounded leakage and PRG expansion}\label{sec:extraction-prg}

We need extraction twice: from binary columns with leakage, and from the parities of short openings. In the parity variant, read $R$ in the second assertion as a separate integer-valued random vector $X\in\Z^m$, independent of $v$. It need not be binary.

\begin{lemma}[Extraction with bounded leakage]\label{lem:extraction}
Let $A \in \Zq^{n \times m}$ be uniform, let $R \in \{0,1\}^m$ be uniform, and let $Z = Z(R)$ take at most $J$ values, with $(R, Z)$ independent of $A$. Then
\[
  \Delta\bigl((A, Z, AR \bmod q),\; (A, Z, U)\bigr)
  \le \frac{1}{2}\sqrt{q^n J \, 2^{-m}}.
\]
Similarly, for a uniform row $v^t \in \Zq^{1 \times m}$ independent of $R$, if two independent draws of $R$ have identical coordinate parities with probability at most $\eta$, then $\Delta((v^t, v^t R \bmod q), (v^t, U)) \le \frac{1}{2}\sqrt{q\eta}$.
\end{lemma}

\begin{proof}
For distinct binary vectors $R \ne R'$, their difference has a unit entry $\pm 1$, so $\Pr_A[A(R - R') \equiv 0 \pmod q] = q^{-n}$. Conditional on $Z = z$, expanding the $\ell_2^2$ distance from uniform using two independent draws from the fiber $Z^{-1}(z)$ bounds the mean squared deviation by the conditional collision probability over $A$; averaging over $Z$ bounds the collision contribution by $J 2^{-m}$ by summing over nonempty fibers. Applying Cauchy--Schwarz over outputs and over $(A,Z)$ yields the first inequality. For independent copies $X,X'$ in the parity variant, any difference $X-X'$ with at least one odd coordinate yields a uniform inner product modulo $q = 2^k$, so the collision probability over $v$ is at most $q^{-1} + \eta$; the same Cauchy--Schwarz step gives $\frac{1}{2}\sqrt{q\eta}$. Both bounds extend to independent repetitions sharing a common matrix via a conditional telescope.
\end{proof}

\paragraph{Length-doubling PRG from plain decision-LWE.}
Fix a public uniform matrix $P \in \Zq^{n \times 6n}$ and seed length $K = 2w$. A seed of $2w$ bits supplies $w$ bits for a uniform secret $s \in \Zq^n$ and $w$ bits to sample $6n$ independent bounded LWE errors $e \in [-n^2, n^2]^{6n}$ from the rational product distribution of Section~\ref{sec:short-cosets}, partitioned in lexicographic order and sampled via \emph{one} $w$-bit uniform fraction by recursively subdividing the current interval using each marginal. Since $(2n^2+1)^{6n}$ atoms are partitioned at resolution $2^{-w}$, the total rounding error is at most $(2n^2+1)^{6n} 2^{-w}$, which is negligible (as $6n\lceil\log_2(2n^2+1)\rceil + n < w$). The generator outputs the $6w = 3K$ bits of $s^t P + e^t \pmod q$. By plain decision-LWE, this output on an independent uniform seed is computationally indistinguishable from $3K$ uniform bits given $P$. Truncating to the first $2K$ bits defines a length-doubling generator $G : \{0,1\}^K \to \{0,1\}^{2K}$. Iterating $G$ (retaining one $K$-bit half as state and emitting the other) expands any seed to any fixed polynomial length; replacing steps sequentially from the start by independent uniform pairs proves pseudorandomness by the hybrid telescope, including in the presence of auxiliary computations using $P$ that the reduction can run.

\section{A Local Selective IBE}\label{sec:local-ibe}

At a single vertex we need just enough identities to select the next labels or to stop. The local parameters are $p = n^8$, $a = \lceil\log_2(4p + 1)\rceil \le n$, $m = 5w$, $d_{\mathrm{loc}} = m + aw \le n^4$, and $S_{\mathrm{loc}} = n^{12}$. A local identity is an $a$-bit index $z = (z_1, \dots, z_a) \in \{0,1\}^a$, using concatenation in displayed order and little-endian digits within each residue or index. We require one fixed terminal index and the $4p$ distinct indices $(b, i, j)$ for $b, j \in \{0,1\}$ and $1 \le i \le p$ (placed after the terminal index). Write $G_{\mathrm{lat}} = G_n \in \Zq^{n \times w}$.

\begin{itemize}
\item \emph{Local setup.} Sample uniform $A_0 \in \Zq^{n \times 4w}$, uniform binary $R \in \{0,1\}^{4w \times w}$, independent uniform $B_1, \dots, B_a \in \Zq^{n \times w}$, and uniform $u \in \Zq^n$. The public matrix is $A = [A_0 \mid A_0 R + G_{\mathrm{lat}}] \in \Zq^{n \times m}$. The local public key is $(A, (B_i)_{i=1}^a, u)$, zero-padded to exactly $p$ bits (feasible since $w(d_{\mathrm{loc}}+1) \le p$). Retain $R$ as the local trapdoor.
\item \emph{Local key extraction.} For index $z \in \{0,1\}^a$, define
\[
  F_z = \bigl[A \;\big|\; (B_i - z_i G_{\mathrm{lat}})_{i=1}^a\bigr] \in \Zq^{n \times d_{\mathrm{loc}}}.
\]
Sample a short vector $x \in \Z^{d_{\mathrm{loc}}}$ satisfying $F_z x \equiv u \pmod q$ at width $S_{\mathrm{loc}}$ via Section~\ref{sec:short-cosets}, using the gadget trapdoor formed by stacking $-R$, $I_w$, and zeros vertically. Deterministically, $\|x\| \le 2n S_{\mathrm{loc}}\sqrt{d_{\mathrm{loc}}} \le n^{16}$ for every coin tape, and even the doubled basis has column norms at most $8 d_{\mathrm{loc}}^2 \le S_{\mathrm{loc}}/n^2$, satisfying Lemma~\ref{lem:short-coset}.
\item \emph{Local encryption and decryption.} To encrypt a bit $\mu \in \{0,1\}$ under index $z$, sample fresh uniform $s \in \Zq^n$, bounded errors $e \in [-n^2, n^2]^m$ and $e_0 \in [-n^2, n^2]$ as in Section~\ref{sec:short-cosets}, and independent uniform binary matrices $J_1, \dots, J_a \in \{0,1\}^{m \times w}$. Output
\[
  c = F_z^t s + (e, J_1^t e, \dots, J_a^t e) \pmod q, \qquad
  h = u^t s + e_0 + (q/2)\mu \pmod q.
\]
To decrypt using $x$, round $h - x^t c \pmod q$ to the nearer of $0$ and $q/2$ in circular distance (breaking ties toward $0$). Bit strings use independent bit encryptions.
\end{itemize}

\paragraph{Pointwise correctness.}
Since $F_z x \equiv u \pmod q$, the decryption residual $h - x^t c - (q/2)\mu \equiv e_0 - x^t(e, J_1^t e, \dots, J_a^t e) \pmod q$ has magnitude bounded deterministically by
\[
  n^2 + n^{16}\sqrt{d_{\mathrm{loc}}}\, m n^2 < q/4.
\]
This exact congruence and worst-case error bound hold for every generated local key and every encryption tape, including pseudorandom tapes.

The target index is fixed before setup. The caller later submits two equal-length plaintext strings; the challenger encrypts one of them bit by bit, using fresh coins for each bit.

\begin{lemma}[Selective security of the local IBE]\label{lem:local-ibe}
Under plain decision-LWE, the local IBE above is selectively indistinguishable against quantum polynomial-time adversaries making adaptive classical key requests (cached per distinct nontarget index) both before and after a single challenge ciphertext string on a predeclared target index $z_*$.
\end{lemma}

\begin{proof}
The target index $z_*$ is fixed before setup. We use it to program the matrices as in~\cite{ABB10e}: we replace $A$ by a uniform $n \times m$ matrix and set $B_i = A R_i + z_{*,i} G_{\mathrm{lat}} \pmod q$ using independent uniform binary matrices $R_i \in \{0,1\}^{m \times w}$. For every nontarget index $z \ne z_*$, there is a coordinate $i$ with $z_i \ne z_{*,i}$. A trapdoor is obtained by stacking $-(z_{*,i}-z_i) R_i$ in the $A$ block and $(z_{*,i}-z_i) I_w$ in block $i$ (zeros elsewhere), where $z_{*,i}-z_i \in \{1,-1\}$. This satisfies the signed-pivot conditions of Section~\ref{sec:short-cosets}.

To compare key distributions, first replace bounded key sampling by the ideal short coset distribution on all generated keys (costing at most the query count times the uniform sampler error of Lemma~\ref{lem:short-coset}). Because the ideal coset distribution depends only on $(F_z, u)$ and not on the trapdoor used, Lemma~\ref{lem:extraction} (first with $4w$ input bits per column for $A$, then $m = 5w$ input bits per column for each $B_i$) justifies the public-key switch with negligible statistical distance. (If an intermediate uniform matrix yields an empty coset, define an arbitrary failure output; endpoint trapdoors guarantee solvability and the public-key distance bounds absorb such events.)

Next, in a single designated target ciphertext bit, replace the independent matrices $J_i$ by the programmed matrices $R_i$. Fix the error vector $e \in [-n^2, n^2]^m$. For each column $r$ of $R_i$, the leakage $e^t r$ takes at most $J = 2m n^2 + 1$ values; since $w + \log_2 J + 2n < m$, Lemma~\ref{lem:extraction} makes $Ar \bmod q$ statistically close to uniform independently of $e^t r$ on average over $A$. The same calculation without leakage applies to independent $J_i$, yielding the identical intermediate joint law with $(e, A, B_i, u)$ and the target noise. During this statistical transition, nontarget keys are generated via the ideal coset distribution (which never reads $R_i$), after which the bounded programmed-trapdoor sampler is restored; the full matrices $R_i$ are never disclosed.

Finally, embed a plain decision-LWE challenge on $[A \mid u]$ with response $(v, h_0)$ by outputting the target ciphertext bit
\[
  \bigl(v, (R_i^t v)_{i=1}^a\bigr), \qquad h_0 + (q/2)\mu \pmod q.
\]
For an LWE response, this matches the modified encryption up to bounded-error truncation; for a uniform response, the final scalar is independent of $\mu$. Reversing the transitions and telescoping one ciphertext bit at a time proves selective security for adaptively chosen equal-length message strings.
\end{proof}

\section{Adaptive Seed \texorpdfstring{T\kern.06em ree}{Tree} with a Quantum Caller}\label{sec:seed-tree}

A key release in Section~\ref{sec:cpa-core} reveals a whole subtree seed. We must still hide the terminal seed on a path the caller chooses later. We count expansions as in the classical argument of Hofheinz, Kastner, and Klein~\cite{HKK23}. Our representation changes are related to singular value transformation~\cite{GSLW19} and polar decomposition~\cite{LMR20,QR21}, but we derive the estimates and build the circuits explicitly. The reduction inverts its own purified simulation, never an unknown caller channel.

Start from a uniform $K$-bit root seed ($K = 2w$) and expand via the length-doubling generator $G$ of Section~\ref{sec:extraction-prg} into left and right $K$-bit child seeds. Encode each path bit $b \in \{0,1\}$ by the two-bit string $0b$, and write $d(x) = 0x_1\,0x_2\cdots 0x_{|x|}$ for the internal vertex corresponding to $x \in \{0,1\}^*$ (with $d(\epsilon) = \epsilon$). Define the \emph{subtree key} at $x$ as the raw seed at internal vertex $d(x)$, and the \emph{evaluation} at $x$ as the raw seed at the terminal leaf $d(x)1$. Subtree keys and evaluations have disjoint tree addresses (in particular, every strict descendant of $x$ takes continuation edge $0$ from $d(x)$, whereas the evaluation at $x$ takes terminal edge $1$), and child seeds derived locally by a subtree-key holder agree bit for bit with root derivation.

\begin{lemma}[Adaptive quantum seed-tree security]\label{lem:tree}
Under plain decision-LWE, no uniform quantum polynomial-time caller making adaptive classical evaluation and subtree-key requests before and after a single classical challenge path $x_* \in \{0,1\}^*$ can distinguish the real evaluation at $x_*$ from an independent uniform $K$-bit string, provided it never requests an evaluation at $x_*$ nor a subtree key at any prefix of $x_*$ (including $x_*$ itself and including pre-challenge requests). Evaluations at proper prefixes of $x_*$ and subtree keys at strict descendants of $x_*$ are permitted. The caller may maintain arbitrary quantum workspace and invoke any efficiently simulatable auxiliary oracles.
\end{lemma}

\subsection{Matrix trace-moment concentration and polar representation changes}\label{sec:tree-linalg}

At a change of representation we compare two quadratic forms: the weight of a marked branch and its contribution to the final test. We need estimates uniform over the incoming state. Positive square roots and spectral functions of Hermitian matrices act in an orthonormal eigenbasis (obtained inductively by maximizing the real quadratic form on the unit sphere and restricting to the orthogonal complement).

\paragraph{Concentration of matrix lists.}
Let $H(y)$ be a Hermitian matrix of dimension $d'$ with $\|H(y)\| \le B$ for every sample $y$. For a list of $R$ independent draws $y_1, \dots, y_R$, the empirical average $\frac{1}{R}\sum_{j=1}^R H(y_j)$ approximates $\mathbb{E}[H(y)]$ within operator norm $\delta$ except with probability at most
\begin{equation}\label{eq:matrix-conc}
  d' \, r \left(\frac{2Br}{\delta \sqrt{R}}\right)^{2r}
\end{equation}
for every integer $r \ge 1$. Indeed, expand $\operatorname{Tr}\bigl((\sum_{j=1}^R (H(y_j) - \mathbb{E}[H(y)]))^{2r}\bigr)$. Any word containing an index $j$ exactly once has expectation zero by independence even for noncommuting matrices. Every surviving word uses at most $r$ distinct indices; the number of such words is at most $r R^r r^{2r}$, and each centered factor has norm at most $2B$, giving absolute trace at most $d'(2B)^{2r}$. If the centered sum has operator norm exceeding $R\delta$, its $2r$-th power has trace at least $(R\delta)^{2r}$; Markov's inequality yields~\eqref{eq:matrix-conc}.

For polynomially many qubits of caller workspace and polynomially long classical histories, choose $r$ larger than the sum of those bit bounds plus $n$, and let $R$ be a power of two at least $(8Br/\delta)^2$. A union bound then holds simultaneously over \emph{every} ordinary classical history in the specified encoding. Throughout Section~\ref{sec:seed-tree}, all probabilistic identities and concentration estimates are conditional on a fixed public generator matrix $P$, while computational generator comparisons average over its uniform marginal. The bound is applied solely to ordinary simulated histories (excluding list storage) and to operators depending on a list only as averages of single-sample maps; this permits the reached history or input state to be correlated with the list.

\paragraph{Polar isometries and noncommuting Gram comparisons.}
Suppose a linear map $V$ into a larger Hilbert space satisfies $I \preceq M = V^\dagger V \preceq C I$, where $V/\sqrt{C}$ is the successful branch of a known polynomial-size unitary $U$ acting on clean ancillas (projected onto by $P_{\mathrm{succ}}$). Define the isometry
\[
  J_V = V M^{-1/2}.
\]
For polynomial $C$, both $J_V$ on the input space and $J_V^\dagger$ on $\im(V)$ admit polynomial-size unitary implementations to any inverse-polynomial operator norm error:
\begin{enumerate}
\item Let $P_0$ project onto clean input ancillas and set $Q_0 = U^\dagger P_{\mathrm{succ}} U$. Let $\{e_j\}$ be an orthonormal eigenbasis of $P_0 Q_0 P_0$ on the input space with eigenvalues $\alpha_j^2 \ge 1/C$, and put $f_j = Q_0 e_j / \alpha_j$. Then $\{f_j\}$ is orthonormal and $\langle e_i, f_j\rangle = \alpha_j \delta_{ij}$. The Hermitian operator $S_0 = P_0 + Q_0 - I$ satisfies $S_0 e_j = \alpha_j f_j$ and $S_0 f_j = \alpha_j e_j$, so its operator sign $\operatorname{sgn}(S_0)$ maps $e_j \mapsto f_j$ on each invariant two-dimensional (or one-dimensional, when $\alpha_j = 1$) subspace. Following $\operatorname{sgn}(S_0)$ by $U$ produces $J_V$ with success flags fixed.
\item To realize $\operatorname{sgn}(S_0)$, apply the two reflections $2P_0 - I$ and $2Q_0 - I$ on opposite values of an auxiliary control qubit, between two Hadamards on that qubit. The resulting Hermitian unitary $D$ has top block $S_0$ on the subspace $\Pi$ where the auxiliary qubit is $0$. For any top-space unit eigenvector $v$ of $S_0$ with eigenvalue $\mu$ (where $|\mu| \ge 1/\sqrt{C}$ on the relevant subspaces), if $|\mu|=1$ the walk acts on $v$ by the scalar $\mu$. Otherwise $Dv = \mu v + \sqrt{1-\mu^2}\,v'$ with $v'$ orthogonal to $\Pi$, so $(2\Pi - I)D$ acts on $\operatorname{span}\{v, v'\}$ with eigenvalues having real part $\mu$. Applying Hadamard, controlled $(2\Pi - I)D$, and Hadamard on a fresh ancilla qubit outputs $0$ with probability $(1+\mu)/2$ while preserving the eigenstate. We repeat the test coherently on $N$ ancillas, apply the phase dictated by the majority sign and uncompute. Only the wrong-majority component acquires an incorrect sign. Its norm is the square root of its probability, and the sign error costs at most twice this norm. Since the sample-mean variance is at most $1/(4N)$, Chebyshev's inequality bounds the wrong-majority probability by $1/(N\mu^2) \le C/N$. By orthogonality of the eigenspaces, the same norm error holds on arbitrary superpositions, and choosing $N = \poly(n)$ suffices for any inverse-polynomial precision. Reversing the circuit achieves the same error for $J_V^\dagger$ on its image domain $\im(V)$, and the entire circuit may be controlled on an untouched classical history register.
\end{enumerate}

Now let $V, W$ be two such maps with possibly different output encodings, with $M = V^\dagger V$ and $G = W^\dagger W$ both satisfying $I \preceq M, G \preceq CI$. On $\im(V)$, the transition isometry $J_W J_V^\dagger$ maps
\[
  V\psi \longmapsto W G^{-1/2} M^{1/2} \psi.
\]
The square roots need not commute. Writing $A = M^{1/2}$ and $B = G^{1/2}$ gives $A(A-B) + (A-B)B = M - G$. Since $A, B \succeq I$, differentiating $e^{-At}(A-B)e^{-Bt}$ and integrating from $0$ to $\infty$ gives
\[
  A - B = \int_0^\infty e^{-At}(M - G)e^{-Bt}\,dt,
\]
whence $\|M - G\| \le \eta$ implies $\|A - B\| \le \eta \int_0^\infty e^{-2t}\,dt = \eta/2$, and because $\|B^{-1}\| \le 1$, the multiplier $B^{-1}A = I + B^{-1}(A-B)$ satisfies $\|B^{-1}A - I\| \le \eta/2$ with no commutativity assumption on $M$ and $G$. Consequently, if the pulled-back output test effects $E_V, E_W$ satisfy $\|E_V - E_W\| \le \eta \le 1$ and $0 \preceq E_V, E_W \preceq C I$, then expanding the quadratic form with multiplier $I + E$ (where $2\|E\| + \|E\|^2 \le 2\eta$) shows that the output test probability on $V\psi$ changes by at most $(1 + 2C)\eta \|\psi\|^2$. We have compared the designated test, not the contents of the list registers.

\subsection{Lazy server and counted marked events}\label{sec:tree-events}

Consider a lazy classical tree server. Vertices of the form $d(x)$ and $d(x)0$ are internal, while $d(x)1$ is terminal. A subtree-key request stops at $d(x)$ without expanding it. The server expands the root unconditionally at initialization. It expands each other internal vertex at most once, just before a query first needs a child. A released seed suffices to answer future queries in its subtree locally. The server records the release even at an expanded vertex. An evaluation returns its terminal seed. When a legal challenge $x_*$ arrives, the server expands the remaining internal vertices on its path and stops just before returning the terminal seed at $d(x_*)1$; call this stop the \emph{final event}, after which no further events are counted. If no legal challenge occurs, assign output test value $0$; illegal post-challenge requests likewise follow a fixed zero-test convention.

The remaining counted events (including the compulsory root expansion) are the points immediately before first expanding an unreleased internal vertex that has no released ancestor. Branches covered by a released subtree generate no such events. By the caller's query bound $Q$ and path-length bound $D_A$, the total number of events including the final event is at most $T = 2 + (Q+1)(2D_A + 1) \ge 2$. Every proper ancestor of a counted event had its own earlier expansion event, and no seed along the ancestry down to an event was disclosed prior to that event.

\paragraph{Marked executions and histories.}
A \emph{marked execution} retains the classical transcript, server state, caller quantum state, and purifying records only up to the chosen mark. For a mark inside a selected child subtree, terminate with zero success amplitude if that child or any of its ancestors is released before reaching the mark; likewise exclude a previously evaluated terminal leaf as the final event. At any internal mark, the output test is $0$. At the final mark, supply either the genuine terminal seed ($\beta = 0$) or a fresh independent uniform seed ($\beta = 1$), simulate all remaining interaction, and output the caller's decision bit. Every legal post-challenge query diverges from the marked path before it can request a raw seed on that path. The simulation thus needs only off-path sibling seeds, prior public records and separate auxiliary data. The same holds when advancing from an internal mark toward a deeper mark, provided branches releasing a selected ancestor are aborted \emph{before} the release; other subtrees retain genuine seeds.

At an internal expansion event at vertex $u$, let $h$ denote a fixed ordinary classical history just prior to expansion, omitting the raw seed at $u$ and unnecessary path ancestors (retaining off-path sibling seeds, release/traversal records, public parameters, and ordinary auxiliary checker records). Because the raw seed at $u$ has never been read prior to $h$, sibling seeds suffice to recompute all other subtrees, and ancestor releases kill deeper-mark summands by address comparison without ever reading the parent seed. Enforce caller clocks, syntax checks, and request budgets in every suffix circuit with zero test for out-of-budget continuations, so all operators are well-defined on the entire cut input space.

For a fixed child seed pair $y = (y_0, y_1)$ at $u$, define $V_h(y)$ as the unnormalized direct sum of purified simulations stopped at \emph{each} eligible event in the subtree rooted at $u$ (including $u$ itself): for each ordinal $j \in \{1, \dots, T\}$, run until the $j$-th eligible event in this subtree (rejecting if absent), retaining orthogonal ordinal and transcript registers. The $j = 1$ summand is the identity on the incoming state (stopping at $u$ itself); subsequent ordinals use $y$ at $u$ and genuine expansions thereafter. The output test reads the mark and evaluates the caller's test only on the final-event summand. Writing $M_h(y) = V_h(y)^\dagger V_h(y)$ and $E_h^\beta(y)$ for the pulled-back Gram matrix and test effect, we have on the entire input space
\[
  I \preceq M_h(y) \preceq T I, \qquad 0 \preceq E_h^\beta(y) \preceq M_h(y).
\]
The upper bound holds because each ordinal summand is part of an isometry, while the current-stop ($j = 1$) summand ensures the lower bound $I$ on \emph{every} input state without dividing by a rare path probability. With genuine randomness, every legal execution reaches a unique final event, so summing over orthogonal transcripts yields total final-event squared mass equal to the ordinary probability of reaching a legal challenge.

\subsection{\texorpdfstring{T\kern.06em wo}{Two} representations of the next frontier}\label{sec:tree-reps}

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Register or operation & Treatment at a cut \\
\midrule
Pre-child history & Read the separate classical record \\
List index and suffix ordinal & Keep coherent through the inverse \\
Caller workspace & Preserve entanglement with any reference \\
Suffix and inverse & Run locally from the caller description \\
\bottomrule
\end{tabular}
\end{center}
Let $C \ge 4(T + 1)$ be the minimal power of two. Lists $\mathcal{Y}, \mathcal{Z}$ of $R$ seed pairs are classical and unobserved by the caller, whereas list indices inside a map remain coherent. Define two linear maps whose scaled versions $V/\sqrt{C}$ and $W/\sqrt{C}$ are realized as clean branches of polynomial-size unitaries:
\begin{enumerate}
\item \emph{Current representation $V_h^{\mathcal{Y}}$.} Given a classical list $\mathcal{Y} = (y_1, \dots, y_R)$, prepare a uniform coherent index $j \in [R]$ and apply $V_h(y_j)$ via a reversible multiplexer, retaining $j$ to separate summands. Realize $1/\sqrt{C}$ with a uniform ordinal register of size $C$ rejecting unused ordinals. Its Gram matrix and test effect are the list averages $\frac{1}{R}\sum_{j=1}^R M_h(y_j)$ and $\frac{1}{R}\sum_{j=1}^R E_h^\beta(y_j)$.
\item \emph{Next representation $W_h^{\mathcal{Z}}$.} Given a fresh classical list $\mathcal{Z}$, form one current-stop summand (retaining the input) plus two orthogonal child summands $b \in \{0,1\}$. In summand $b$, generate a uniform $K$-bit sibling seed for child $1-b$, and run the pre-challenge server until the first expansion event of child $ub$ (or, if $ub$ is terminal, its final event), rejecting if $ub$ or an ancestor is released first or the event never occurs. If $ub$ is internal and reached at ordinary history $h'$, append $V_{h'}^{\mathcal{Z}}$ using the \emph{same} list $\mathcal{Z}$ for both children and all $h'$. If $ub$ is terminal and reached as the final event, tensor a fresh uniform terminal seed (independent of $\beta$) for the genuine challenge answer. Encode the ordinal as either the current stop or a pair $(b, j')$ with $T$ slots per child (one slot for a terminal child), realizing $W_h^{\mathcal{Z}}/\sqrt{C}$ directly without compounding normalization losses. Both $V_h^{\mathcal{Y}}$ and $W_h^{\mathcal{Z}}$ satisfy $I \preceq V^\dagger V, W^\dagger W \preceq CI$ for every list.
\end{enumerate}

\paragraph{Operator partition and mean identities.}
Fix $h$ and a child $b \in \{0,1\}$. For a fixed sibling seed $s \in \{0,1\}^K$, let $A_{b,s,\tau}$ denote the linear map taking an incoming caller vector to the unnormalized state at the first cut for child $ub$ with ordinary pre-cut classical record $\tau$ (absorbing coin square-root amplitudes, omitting runs without such a cut). These blocks satisfy $\sum_\tau \|A_{b,s,\tau}\phi\|^2 \le \|\phi\|^2$ and never read the hidden seed of child $ub$. For an internal cut $h' = h'(b, s, \tau)$, set
\[
  (M'_{h'}, E'_{h'}) = \mathbb{E}_{r \gets U_K}\bigl(M_{h'}(G(r)),\; E_{h'}^\beta(G(r))\bigr);
\]
for a terminal cut, set $M'_{h'} = I$ and let $E'_{h'}$ be the final test effect averaged over a uniform terminal seed. Suppressing subscripts on $A = A_{b,s,\tau}$, average the Gram matrices and test effects, not the amplitude maps. For both $V_h(y)$ over a uniform seed pair $y \gets U_{2K}$ and $W_h^{\mathcal{Z}}$ over an i.i.d.\ list $\mathcal{Z} \gets G(U_K)^R$ the resulting means satisfy
\begin{equation}\label{eq:mean-partition}
  \overline{M}_h = I + \sum_{b=0}^1 \mathbb{E}_s \sum_\tau A^\dagger M'_{h'} A,
  \qquad
  \overline{E}_h = \sum_{b=0}^1 \mathbb{E}_s \sum_\tau A^\dagger E'_{h'} A.
\end{equation}
For $V_h(U_{2K})$, partitioning each non-root marked history by its first path child assigns each mark uniquely: prior to the first event in child $ub$, only the uniform sibling seed is read, and upon reaching that event the unused seed of $ub$ remains uniform and is used solely through $G(r)$ (internal) or the terminal answer; changing ordinal naming preserves quadratic forms by orthogonality of classical transcripts. For $W_h^{\mathcal{Z}}$, equation~\eqref{eq:mean-partition} follows directly from its orthogonal summands.

Moreover, for any \emph{fixed} list $\mathcal{Z}$, the Gram and effect of $W_h^{\mathcal{Z}}$ are averages of single-entry matrices of norm at most $C$ (since the prefix computation $A_{b,s,\tau}$ does not depend on the list index, with a dummy uniform index on summands that ignore it). To see which register we may measure, observe that the internal-child block of $W_h^{\mathcal{Z}}$ at $(b, s, \tau)$ factors explicitly as
\begin{equation}\label{eq:image-preservation}
  2^{-K/2} V_{h'}^{\mathcal{Z}} A_{b,s,\tau}.
\end{equation}
Keeping the pre-cut record $\tau$ in a separate register (with a prefix clock idling to a public bound before launching the suffix with a fresh clock) ensures that measuring the ordinary pre-child history $h'$ leaves the live state strictly inside $\im(V_{h'}^{\mathcal{Z}})$ with coherent list index and ordinal, even after multiplying the input to $W_h^{\mathcal{Z}}$ by $(W^\dagger W)^{-1/2}$ or tensoring with an arbitrary reference register. Only this cut record may be read here, not the suffix ordinal or the list index: the next inverse acts on their joint coherent image. Because the final test is diagonal on classical pre-child histories, measuring $h'$ preserves the output test probability.

\subsection{Hybrid telescope, precision, and terminal independence}\label{sec:tree-telescope}

\begin{proof}[Proof of Lemma~\ref{lem:tree}]
The normalization loss occurs once, at the root. We implement $V^{\mathcal{Y}}/\sqrt{C}$ using an i.i.d.\ list $\mathcal{Y} \gets G(U_K)^R$ (returning $0$ on failure). Before we change representations the output test probability is $1/C$ times the real tree experiment's test probability for game bit $\beta$. The root expands before any query. A pre-challenge request for its seed precludes a final mark; a post-challenge release is forbidden. These branches stop without the root preimage.

For $i = 0, 1, \dots, D_0 = 2D_A + 1$ and list distribution $\mathcal{D} \in \{\mathcal{P}, \mathcal{U}\}$ (where $\mathcal{P} = G(U_K)^R$ and $\mathcal{U} = (U_{2K})^R$), define hybrid $F_i^\beta(\mathcal{D})$ as follows: execute the first $i$ frontier transitions using uniform lists $\mathcal{U}$ at depths $0, \dots, i-1$ and list law $\mathcal{D}$ at frontier depth $i$, then immediately run the final test on all remaining marked branches. Only the first of the following two changes is computational:
\begin{enumerate}
\item \emph{PRG list switch $F_i^\beta(\mathcal{P}) \to F_i^\beta(\mathcal{U})$.} We change the entire depth-$i$ list from i.i.d.\ $G(U_K)$ to i.i.d.\ uniform pairs everywhere it is used in the implemented circuit (including inside the preceding polar normalizer if $i \ge 1$). The circuit uses only list entries and the public matrix $P$ (never a seed preimage). We can therefore telescope over $R$ classical samples in identical implemented circuits.
\item \emph{Frontier representation change $F_i^\beta(\mathcal{U}) \to F_{i+1}^\beta(\mathcal{P})$.} We sample a fresh i.i.d.\ list $\mathcal{Z} \gets \mathcal{P}$ for depth $i+1$. On the unique live internal branch at measured history $h$ (in $\im(V_h^{\mathcal{Y}})$), we apply the polar transition $J_W J_V^\dagger$ with $V = V_h^{\mathcal{Y}}$ and $W = W_h^{\mathcal{Z}}$. We return $0$ on a current stop and apply the final test on a terminal stop. For an internal child we measure the ordinary pre-child history $h'$ on an internal child (leaving its state in $\im(V_{h'}^{\mathcal{Z}})$ by~\eqref{eq:image-preservation}). Earlier stopped branches are unaffected since $\mathcal{Z}$ did not appear before depth $i$.
\end{enumerate}

The obstacle in step~2 is that the live history may depend on the lists. We apply~\eqref{eq:matrix-conc} with $\delta = \eta/2$ simultaneously across all ordinary histories $h$ and both bits $\beta \in \{0,1\}$ to the Gram matrices and test effects of both $V_h^{\mathcal{Y}}$ and $W_h^{\mathcal{Z}}$ (whose respective means coincide by~\eqref{eq:mean-partition}). Except with negligible bad-list probability, both the Gram difference and test-effect difference are at most $\eta$ simultaneously for every reachable $h$. In the ideal isometry experiment, because $M_h \succeq I$, the sum of $\|\psi_h\|^2$ across all live states $V_h \psi_h$ (with branch weights absorbed) is at most $1$, so by Section~\ref{sec:tree-linalg} the ideal transition changes the test probability by at most $(1 + 2C)\eta$ plus the bad-list probability, with no factor depending on the reciprocal of a rare path probability.

The controlled circuits inside $J_V^\dagger$ and $J_W$ simulate the ordinary caller and its suffix continuations. They do not invoke earlier polar normalizers, so the circuit size stays polynomial.

At depth $D_0 = 2D_A + 1$, no internal child can reach a legal challenge, so every nonzero test occurs on a terminal child of a changed representation. The pre-answer maps and normalizers are independent of $\beta$, and at every terminal stop the genuine terminal seed is an independent uniform register tensored after the computation reaching that leaf (preserved by multiplying the input of $W$ by its normalizer). Since legal post-challenge queries never read that terminal leaf, tracing out unused registers proves exact equality of the ideal output test probabilities for $\beta = 0$ and $\beta = 1$ at $F_{D_0}^\beta(\mathcal{U})$.

Suppose a caller achieves a distinguishing gap of at least $n^{-a_0}$ infinitely often. To keep accumulated transition errors below the gap after root normalization, we take
\[
  \eta = \frac{n^{-a_0}}{100\, C(1+2C)(D_0+1)},
  \qquad
  e = \frac{\eta}{100(D_0+1)},
\]
and implement each forward or inverse polar isometry to operator-norm error at most $e$. Each implemented hybrid endpoint contains at most $2D_0$ forward or inverse isometries, differing from its ideal counterpart by at most $4D_0 e$ in test probability. Across one $\beta$-chain there are at most $D_0$ representation-change charges of $(1+2C)\eta + 8D_0 e$ plus negligible bad-list probabilities and a final endpoint difference of at most $4D_0 e$, totaling strictly below $n^{-a_0}/(4C)$ eventually. In every PRG list-switch step, the signed gaps telescope \emph{exactly} across the implemented circuits before any ideal comparison, so $e$ is never multiplied by $R$. Summing both chains ($\beta = 0$ and $\beta = 1$) leaves a total signed PRG gap exceeding $n^{-a_0}/(2C)$, yielding a uniform polynomial-time distinguisher for $G$ (and hence plain decision-LWE).
\end{proof}

\section{The Adaptive CPA Core}\label{sec:cpa-core}

\subsection{One-use garbled circuits}\label{sec:garbling}

An edge must pass labels for the next circuit without carrying that circuit inside it. We first describe how to garble one piece. Fix a Boolean circuit topology with fan-in-$2$ gates and fresh output wires (duplicating wires with multiple fan-out at a gate so each occurrence is tracked separately). Hardwired constants, private tapes, and secret parameters are represented as extra input wires whose active labels alone are supplied by the garbler. Each wire carries two labels consisting of independent $K$-bit seeds and complementary color bits in uniform random order. Expand each label seed via Section~\ref{sec:extraction-prg} into one $(K+1)$-bit pad per outgoing gate occurrence and per possible color bit of the sibling input wire. For every gate and each of the four color pairs, publish the XOR of the corresponding output wire label with the two corresponding pads; output wires carry a color-to-bit decoding table. Evaluation follows the unique active row per gate and recovers the output via exact XOR cancellation.

Given the public parameters, a uniform efficient procedure jointly samples the circuit, its input and any auxiliary data, including a retained quantum state. These may be correlated with one another but are independent of the fresh coins for this garbling. The lemma uses this convention, not arbitrary advice.

\begin{lemma}[Simulation security of one-use garbling]\label{lem:garble}
Given only the circuit topology and its output bit vector, an efficient simulator produces garbled tables, active constant labels, and active input labels computationally indistinguishable from real garbling (even jointly with auxiliary data correlated with the circuit and input, provided such data does not read the fresh garbling coins). Label size $K+1$ is independent of circuit size.
\end{lemma}

\begin{proof}
The simulator samples uniform active seeds and colors for all wires, computes the active row of every gate honestly, fills the remaining three rows with independent uniform $(K+1)$-bit strings, and sets each output decoder to map the active color to the prescribed output bit. Why can the simulator fill these rows independently? In topological order from inputs to outputs, we replace each inactive-label pad expansion by uniform strings via Section~\ref{sec:extraction-prg}. At this point uniform pads from inactive inputs already mask all inactive incoming rows of earlier gates. We may sample those rows uniformly even for an active output label. The current inactive seed thus appears only in its own pad expansion. Each outgoing row has a distinct pad position, so replacing those pads makes all three non-active rows uniform and independent. Withholding initial inactive input labels (and copying repeated output wires to fresh final wires first) yields the exact simulator distribution.
\end{proof}

\subsection{Keys, delegation, garbled-path encryption, and correctness}\label{sec:cpa-scheme}

Each CPA core independently samples a uniform public PRG matrix $P \in \Zq^{n \times 6n}$ and a uniform $K$-bit root seed; $P$ is shared across tree expansion, tape generation, and garbling within that core. Write $N(x)$ for the local Section~\ref{sec:local-ibe} IBE instance at path vertex $x \in \{0,1\}^*$ and $P_x \in \{0,1\}^p$ for its zero-padded local public key. Expanding the Section~\ref{sec:seed-tree} evaluation seed at $x$ yields a deterministic tape partitioned into disjoint fixed-size slots for local setup and for extracting a key at each local index (padding each table precision of Section~\ref{sec:short-cosets} to a common polynomial budget so repeated extractions at the same index return the identical key).

\begin{itemize}
\item \emph{Core setup.} Publish $(P, P_\epsilon)$ and retain the $K$-bit root seed.
\item \emph{Key generation and delegation.} For each bit edge $x \to xb$, the parent node $N(x)$ issues the edge bundle
\[
  D_{x,b} = \bigl(P_{xb}[i],\; \LocalKey_{N(x)}(b, i, P_{xb}[i])\bigr)_{i=1}^p.
\]
A core secret key for $x = b_1\cdots b_d$ consists of the address $x$, the $d$ edge bundles $D_{\epsilon, b_1}, \dots, D_{b_1\cdots b_{d-1}, b_d}$, the subtree seed at $d(x)$, and the terminal local key of $N(x)$. Delegation from $x$ to $xy$ keeps the existing edge bundles, derives the new edge bundles for $y$ deterministically from the subtree seed at $d(x)$, replaces the subtree seed by that of $d(xy)$, and replaces the terminal key by that of $N(xy)$. Direct generation from the root computes the exact same bit string, omitting every proper ancestor's raw seed and terminal key.
\item \emph{Encryption.} To encrypt bit $m$ under $x = b_1\cdots b_d$:
  \begin{enumerate}
  \item Form the terminal Boolean circuit that takes a $p$-bit local public key as variable input and encrypts $m$ under the local terminal index using hardwired fresh private encryption coins; garble it via Section~\ref{sec:garbling}.
  \item For $j = d-1, \dots, 0$ backwards, form the edge Boolean circuit that takes a $p$-bit local public key as variable input and encrypts \emph{both} next-stage input labels at every position $i \in \{1,\dots,p\}$---namely all $K+1$ bits of label $v \in \{0,1\}$ encrypted under local index $(b_{j+1}, i, v)$ using hardwired fresh coins---and garble it. The padded local public-key parser inside each circuit is total and ignores zero padding.
  \end{enumerate}
  Output the initial input labels selected by $P_\epsilon$ followed by the $d+1$ garblings (tables, active constant labels, and output decoders) in order $j = 0, \dots, d$. Notice that each edge circuit hardwires only the $2p(K+1)$ next input label bits---never the next garbled circuit---so circuit size is strictly independent of $d$.
\item \emph{Decryption.} Start with the root input labels. For $j = 0, \dots, d-1$, evaluate the $j$-th garbled circuit to obtain the $2p(K+1)$ local bit ciphertexts, and decrypt the $p(K+1)$ active bit ciphertexts using the $j$-th edge bundle $D_{b_1\cdots b_j, b_{j+1}}$ to recover the next active input labels. (At $d = 0$, no edge steps occur.) Finally evaluate the terminal garbled circuit and decrypt using the terminal local key. Malformed inputs return a deterministic default.
\end{itemize}

\paragraph{Pointwise correctness without noise accumulation.}
The induction on $j$ has a discrete invariant. The worst-case local noise bound of Section~\ref{sec:local-ibe} and exact XOR cancellation in Section~\ref{sec:garbling} recover precisely the next active label bits. This proves perfect correctness at every finite depth $d$ and on every coin tape. Neither lattice noise nor a growing short-vector norm passes to the next level.

\subsection{Adaptive quantum CPA security}\label{sec:cpa-proof}

\begin{lemma}[Adaptive CPA security of the core]\label{lem:cpa-core}
Under plain decision-LWE, the HIBE core of Section~\ref{sec:cpa-scheme} is adaptively $\mathrm{IND\text{-}ID\text{-}CPA}$ secure against quantum polynomial-time adversaries making adaptive classical key-release queries before and after a classical challenge $(x_*, m_0, m_1)$.
\end{lemma}

\begin{proof}
Fix a challenge bit $b \in \{0,1\}$ and a caller with polynomial path-length bound $D_A$. We must simulate a layer before changing the inactive labels it encrypts. Starting at the root $j = 0$ and proceeding to the terminal layer $j = |x_*|$ (scheduled up to $D_A$, skipping absent depths and handling each possible terminal depth separately), we replace each challenge garbled circuit and its active input labels by the Lemma~\ref{lem:garble} simulator evaluated on its true output under the real path public keys, and then zero out all inactive next-label plaintexts inside that simulated output before moving to layer $j+1$:
\begin{itemize}
\item At each layer the reduction can jointly generate the circuit, input and auxiliary view from the public parameters by running the caller and the honest algorithms up to this point. It draws the current garbling coins independently. At layer $0$ only the active labels selected by $P_\epsilon$ are exposed, so Lemma~\ref{lem:garble} applies immediately.
\item After simulating layer $u$ preceding challenge edge $b'$, we replace the encrypted label plaintext at each inactive local index $(b', i, 1 - P_{ub'}[i])$ with zeros, one position $i$ at a time. No lawful key release ever uses the opposite index $(b', i, 1 - P_{ub'}[i])$ at $N(u)$, because legal edge bundles use only $P_{ub'}[i]$ for branch $b'$ and $P_{u(1-b')}[i]$ for branch $1-b'$. Once all $p$ inactive labels at layer $u$ are zeroed, layer $u+1$ exposes only its active input labels, allowing Lemma~\ref{lem:garble} to simulate layer $u+1$ next.
\item Finally, after simulating the terminal garbling at $x_*$, replace its single encrypted message bit $m_b$ with $0$. Lawful key releases never reveal the terminal key of $N(x_*)$, even for strict descendants of $x_*$. At this final hybrid, the view is identical for $b = 0$ and $b = 1$.
\end{itemize}

It remains to justify one plaintext change at depth $j$ (at node $u$ of the challenge path, while all other nodes retain their true deterministic tapes). We do this without guessing the entire path:
\begin{enumerate}
\item \emph{Slot guessing.} We number distinct depth-$j$ vertices chronologically as their local tapes are first needed across setup, classical key releases, and challenge generation (including the challenge-path vertex at depth $j$), padding the polynomial bound up to a power of two $Q$. Exactly $\log_2 Q$ fair bits select $s\in[Q]$. Before any complementation the test returns $0$ on a dummy or unmatched slot, absent or illegal challenge, inactive operation or abort. Since pre-challenge views coincide and the guess is unused until the final check, the signed gap equals $1/Q$ times the original gap.
\item \emph{Seed-tree replacement.} In each neighboring endpoint, invoke Lemma~\ref{lem:tree} to replace the evaluation seed at the guessed slot vertex by an independent uniform $K$-bit string upon first use, querying the tree challenger for evaluations of all other needed vertices and requesting raw subtree keys only for released HIBE keys. Abort with test $0$ if the guessed vertex or any of its prefixes has a released raw subtree key (which cannot happen on a legal match); evaluations of proper prefixes and of children remain legal. Then expand the fresh uniform evaluation seed to independent uniform local tape slots via Section~\ref{sec:extraction-prg}.
\item \emph{Local selective IBE embedding.} With the local tape of the guessed vertex now independent and uniform, embed the Section~\ref{sec:local-ibe} selective IBE challenger there. Preselect the target local index before receiving its public key: either the fixed terminal index, or a uniform guess of $(b', 1 - P_{ub'}[i])$ (at most a factor of $4$ exact signed loss). Abort with test $0$ on any request for the forbidden local index, any forbidden prefix release, or a wrong guess. On a contributing match, the genuine edge bundle at $u$ requests only index $(b', i, P_{ub'}[i]) \ne (b', i, 1 - P_{ub'}[i])$, so all lawful releases are answered by querying and caching nontarget local keys from the selective challenger, while the challenge ciphertext replaces the designated plaintext by an equal-length zero string. Lemma~\ref{lem:local-ibe} bounds this difference as negligible.
\item \emph{Unwinding.} Reverse step~2 in the second endpoint and multiply by the polynomial guessing factors.
\end{enumerate}

Steps~2 and~3 are separate reductions. In step~2 the tree caller implements the adversary and all local primitives internally. Thus the inverse circuits of Section~\ref{sec:seed-tree} never invoke an external local-IBE challenger. In step~3 we generate the tree root locally and use only the local IBE challenger.
\end{proof}

\section{One Reusable Proof Reference String}\label{sec:reusable-crs}

Path length will determine how often we use the proof system, not how large a statement it accepts. Every local gate proof in Section~\ref{sec:path-proof} encodes a directed graph on exactly $N = n^{20}$ vertices. The single public proof reference string $\Gamma$ consists of the shared-shift matrices and rows of Section~\ref{sec:hidden-bits} together with one uniform bit mask $\rho$ from Section~\ref{sec:hb-proof}. Both binding and hiding modes are publicly samplable. \emph{Only $\Gamma$ is reused across gates and ciphertexts}; every invocation of the prover draws fresh kernel vectors and fresh isomorphism coins, carrying zero private state across calls.

\subsection{Shared-shift short openings for hidden bits}\label{sec:hidden-bits}

For a hidden-bit length $4 \le \ell \le n^{300}$, set
\[
  t = (1 + \ell)w, \qquad
  d_{\mathrm{hb}} = \ell t + w \le n^{610}, \qquad
  S_{\mathrm{hb}} = n^{1300}, \qquad
  B = n^{1620}, \qquad
  g = n^{2000}.
\]
Sample independent uniform $n \times w$ matrices $A, B_1, \dots, B_\ell \in \Zq^{n \times w}$ and define
\[
  F_i = \bigl[A \;\big|\; B_1 \;\big|\; \cdots \;\big|\; B_i - G_n \;\big|\; \cdots \;\big|\; B_\ell\bigr] \in \Zq^{n \times t}
  \qquad (1 \le i \le \ell).
\]
For each $i \in \{1, \dots, \ell\}$, publish a row $v_i^t \in \Zq^{1 \times t}$:
\begin{itemize}
\item In \emph{binding mode}, $v_i^t = s_i^t F_i + e_i^t \pmod q$ with independent uniform $s_i \in \Zq^n$ and bounded errors $e_i \in [-n^2, n^2]^t$.
\item In \emph{hiding mode}, $v_i^t$ is independent uniform in $\Zq^{1 \times t}$.
\end{itemize}

\paragraph{Computational mode indistinguishability.}
For any fixed $i$, $F_i$ is marginally uniform, and adding $G_n$ back into block $i$ reconstructs $(A, B_1, \dots, B_\ell)$ from $F_i$ alone. Switching rows $i = 1, \dots, \ell$ one at a time via plain decision-LWE (generating all other rows locally in their current mode) proves computational indistinguishability of binding and hiding modes for the single CRS $\Gamma$, independently of how many times the prover is later invoked (since proving uses only public matrices and rows, never mode secrets).

\paragraph{Sampling commitments and openings.}
Form the block matrix
\[
  H = \bigl[\diag(F_1, \dots, F_\ell) \;\big|\; \mathbf{1}_\ell \otimes G_n\bigr] \in \Zq^{\ell n \times d_{\mathrm{hb}}}.
\]
For each $i \in \{1, \dots, \ell\}$, construct a trapdoor block-column by placing $-I_w$ in slot $B_i$ of \emph{every} row block $1, \dots, \ell$ and placing $D(B_i)$ in the final shared $w$-row block (zeros elsewhere). Multiplying by $H$ yields $G_n$ in row block $i$ and $0$ in every other row block (since $-B_i + G_n D(B_i) \equiv 0 \pmod q$). Moreover, the $\ell w$ pivot rows in row block~$1$ ($w$ per slot $B_i$) form $-I_{\ell w}$, matching the explicit kernel-basis construction of Section~\ref{sec:short-cosets} for $r = \ell n$. Sample a short vector $(\pi_1, \dots, \pi_\ell, z) \in \ker_q H$ at width $S_{\mathrm{hb}}$ and define the shared shift commitment $c = -G_n z \bmod q \in \Zq^n$. Then $F_i \pi_i \equiv c \pmod q$ and deterministically $\|\pi_i\| \le 2n S_{\mathrm{hb}} \sqrt{d_{\mathrm{hb}}} < B$ for all $i$. Even the doubled basis satisfies $8 d_{\mathrm{hb}}^2 \le S_{\mathrm{hb}}/n^2$, meeting Lemma~\ref{lem:short-coset}.

For each $i$, round $v_i^t \pi_i \pmod q$ to bit $b_i \in \{0,1\}$ if its circular distance to $b_i q/2$ is at most $q/4 - g$; otherwise mark the attempt failed. Run $n$ independent attempts and use the first attempt where all $\ell$ coordinates succeed. If all $n$ attempts fail, output the fallback commitment $c = \bot$ with all bits $0$ and empty openings. To verify an opening of bit $b_i$ under ordinary $c \in \Zq^n$, check that $\pi_i \in \Z^t$ is canonically encoded with $\|\pi_i\| \le B$, $F_i \pi_i \equiv c \pmod q$, and $v_i^t \pi_i \pmod q$ lies within circular distance $q/4 - g$ of $b_i q/2$; for $c = \bot$, accept solely $b_i = 0$ with empty opening, encoded by an all-zero coordinate field even when this bit is revealed. Thus completeness is $100\%$, including on fallback.

\paragraph{Binding completion count.}
In binding mode with fixed setup secrets $(s_i, e_i)$, every valid opening $\pi_i$ for $c \in \Zq^n$ obeys
\[
  |e_i^t \pi_i| \le n^2 \sqrt{t}\, B < g < q/4,
\]
so $v_i^t \pi_i - s_i^t c \equiv e_i^t \pi_i \pmod q$ forces $s_i^t c \pmod q$ into the strict nearest-center half around $b_i q/2$. Hence any accepted bit $b_i$ is uniquely determined by $(c, i, s_i, e_i)$, even against computationally unbounded provers. Completing all $\ell$ bits for each $c \in \Zq^n$ by rounding $s_i^t c \pmod q$ (with a fixed tie rule) and including the all-zero completion for $c = \bot$ yields at most $q^n + 1 = 2^w + 1$ fixed completed strings determined solely by the binding-mode setup coins.

\paragraph{Conditional hiding including other openings.}
The choice of which coordinates to open can depend on the entire hidden string. The global parity bound on $\ker_q H$ says too little once the other integer openings $\pi_j$ are known. We need the following conditional product law:
\begin{enumerate}
\item \emph{Existence of individual short kernel bases.} For each fixed $i \in \{1, \dots, \ell\}$, the matrix $F_i$ has $\ell + 1 \ge 5$ independent uniform $n \times w$ blocks. By Lemma~\ref{lem:extraction}, replacing its fifth block by the first four blocks times a uniform binary matrix plus $G_n$ shifts the marginal distribution by at most $\varepsilon_{\mathrm{blk}} = w 2^{-3w/2}/2$ (and every replaced matrix deterministically admits a Section~\ref{sec:short-cosets} kernel basis of norm at most $4t^2$). By a union bound over $i = 1, \dots, \ell$, except with probability at most $\varepsilon_{\mathrm{bases}} \le \ell w 2^{-3w/2}/2$ over the public blocks $(A, B_1, \dots, B_\ell)$, \emph{every} $F_i$ simultaneously admits a short basis of $\ker_q F_i$ with doubled-basis norms satisfying Lemma~\ref{lem:short-coset}. (No algorithm ever needs to compute these individual bases.)
\item \emph{Conditional factorization and parity dimension.} Fix good public blocks and condition on $z$ (hence on $c = -G_n z$). Under the ideal lattice Gaussian on $\ker_q H$, the Gaussian weight $\exp(-(\sum_i \|\pi_i\|^2 + \|z\|^2)/S_{\mathrm{hb}}^2)$ and equations $F_i \pi_i \equiv c \pmod q$ factor completely across $i = 1, \dots, \ell$, so $\pi_1, \dots, \pi_\ell$ are conditionally independent ideal Gaussians on their respective translates of $\ker_q F_i$. For each $i$, the parity image of $\ker_q F_i$ in $\Z^t / 2\Z^t$ has codimension at most $n$ (its quotient is isomorphic via $F_i$ to $\im(F_i) / 2\im(F_i)$, whose cardinality equals the kernel size of doubling on $\im(F_i) \subseteq \Zq^n$, at most $2^n$). By Lemma~\ref{lem:short-coset} applied to the doubled individual basis on every translate with positive mass, the conditional parity collision probability of two independent draws of $\pi_i$ is at most $2^{n-t} + \varepsilon_{\mathrm{parity}}$, where $\varepsilon_{\mathrm{parity}} = \poly(n)(2\sqrt{2n}/n^2)^n$.
\item \emph{Joint replacement keeping conditional openings.} Because $v_i^t$ is uniform and independent of $(F, z, (v_j, \pi_j)_{j \ne i})$, the parity variant of Lemma~\ref{lem:extraction} with $X=\pi_i\in\Z^t$ bounds the average distance of $(v_i^t, u_i = v_i^t \pi_i \bmod q)$ from $(v_i^t, U)$ given $(F, z)$ by $\frac{1}{2}\sqrt{q(2^{n-t} + \varepsilon_{\mathrm{parity}})}$. Summing over $i = 1, \dots, \ell$ and over all $n$ independent attempts, we replace the joint pre-disclosure distribution of all $n$ attempts and all openings by: (i) sampling $z$ from its ideal marginal, (ii) drawing independent uniform residues $u_i \in \Zq$, and (iii) drawing each opening $\pi_i$ independently from its exact old conditional distribution given $(F, v_i, z, u_i)$ (defining arbitrary kernels on measure-zero residues). Each attempt passes rounding with probability at least $1 - 4\ell g/q$ (as each acceptance interval contains $q/2 - 2g + 1$ residues, leaving $4g - 2$ uncovered per coordinate), so all-$n$ fallback has probability at most $(4\ell g/q)^n$, negligible. Conditional on success, the two intervals have equal size, so the rounded bits are independent fair coins independent of $(F, v, z)$, and each opening $\pi_i$ depends only on its own bit $b_i$ and the shared data $(F, v_i, z)$ after integrating $u_i$ over the accepted interval. (This is purely a distributional equivalence; no algorithm runs conditional sampling.)
\end{enumerate}

\subsection{Hamiltonian-cycle proof using hidden bits}\label{sec:hb-proof}

We reduce satisfiability of any public Boolean circuit (with fixed public inputs and output required to be $1$, at most $n^{14}$ gates and inputs as verified for our relation in Section~\ref{sec:gate-relation}) to directed Hamiltonicity of an $N$-vertex graph ($N = n^{20}$) whose vertex count is independent of the public input values.

\paragraph{Circuit-to-graph reduction.}
Assign a Boolean variable to every wire. Encode each fan-in-$2$ gate by four clauses forbidding the four invalid input-output triples; use one- or two-literal clauses for unary gates and fixed public bit constraints, force the output wire to $1$, and add a forced dummy variable if needed. For each variable, build a bidirectional row of vertices consisting of two endpoints and one adjacent pair per literal occurrence, separated from endpoints and from each other by at least one neutral vertex (with a neutral vertex also on empty rows). Place a connector vertex before each row with directed arcs to both endpoints, and arcs from both endpoints to the next connector cyclically. Create one vertex per clause: for a positive occurrence on pair $(a, b)$ add the detour $a \to \mathrm{clause} \to b$, and for a negative occurrence add $b \to \mathrm{clause} \to a$. Before padding, each gap has one neutral vertex. A variable with $r$ occurrences needs $3r+3$ row vertices and one connector. With at most four clauses per wire (plus output and dummy) and three literals per clause, fewer than $100 n^{14}<N$ vertices suffice. Ensure at least four vertices overall and lengthen the first neutral gap to reach $N$.

Any directed Hamiltonian cycle must traverse every neutral vertex via both of its neighbors (a $2$-cycle cannot lie in a longer simple cycle), forcing the exterior adjacencies of every occurrence pair. Hence a pair either uses its internal edge or detours cleanly through its single incident clause, preventing cross-occurrence jumps; each row is traversed monotonically in one direction (encoding truth value), and every clause is visited by at least one true literal. Conversely, any satisfying assignment yields a Hamiltonian cycle efficiently by routing each row in its assigned direction and taking the first true detour per clause.

\paragraph{Hidden-bit trials and shared mask.}
Let $R$ be the smallest power of two with $R \ge 8N^2$, set $J = NR$, and set $b_{\mathrm{cell}} = 2\log_2 R$. One trial parses $RJ b_{\mathrm{cell}}$ hidden fair bits into an $R \times J$ Boolean matrix whose $(r, c)$ cell equals $1$ iff its $b_{\mathrm{cell}}$-bit group is all zeros (probability $1/R^2$). Call a trial \emph{usable} if it contains exactly $N$ ones, all in distinct rows and distinct columns, and the $N \times N$ submatrix on those sorted rows and columns is a single-cycle permutation matrix. A trial proof works as follows:
\begin{itemize}
\item \emph{Unusable trial:} open every bit of the trial; the verifier checks unusability.
\item \emph{Usable trial:} specify the $N$ active rows and $N$ active columns in increasing order, and open all bits outside the active $N \times N$ submatrix to verify every exterior cell is $0$. The prover samples a uniformly random cycle isomorphism $\tau$ from the active $N$-cycle to the witness Hamiltonian cycle (there are $N$ rotations, chosen via bounded rejection within statistical distance $2^{-n}$), publishes $\tau$, and opens every active square cell mapped to a non-arc of the public graph to verify it is $0$. The verifier checks exact positions, counts, bijection, and zero-cell tests without inspecting arc cells.
\end{itemize}
On a usable trial, any accepting second-type proof must identify the exact $N$ ones and therefore certifies a Hamiltonian cycle in the public graph. On ideal fair bits, conditional on usability and the active row/column sets, the active cycle is uniform over all $(N-1)!$ single cycles, so the published bijection $\tau$ is uniform over all $N!$ permutations independently of the witness cycle, and every revealed zero cell is independently uniform over nonzero $b_{\mathrm{cell}}$-bit strings; unusable trials are likewise witness-independent.

The number of ones in a trial is $\mathrm{Bin}(RJ, 1/R^2)$ with mean $RJ/R^2 = N$. Comparing consecutive ratios $\frac{RJ-j}{j+1}\cdot\frac{1}{R^2-1}$ shows that $N$ is the mode, hence $\Pr[\text{exactly } N \text{ ones}] \ge 1/(RJ + 1)$. Given $N$ ones, their locations are uniform without replacement; a union bound over $\binom{N}{2}$ pairs bounds row or column collisions by $\binom{N}{2}(1/R + 1/J) < 1/2$. Given distinct rows and columns, the resulting uniform permutation is a single cycle with probability $1/N$. Thus each trial is usable with probability at least $1/[2N(RJ+1)]$. Setting
\[
  H_0 = 2N(RJ + 1)(w + 2n + 2), \qquad \ell = H_0 RJ b_{\mathrm{cell}},
\]
and requiring all $H_0$ independent trials to pass makes the probability of zero usable trials at most $\exp(-(w + 2n + 2))$.

Finally, include an independent uniform mask $\rho \in \{0,1\}^\ell$ in $\Gamma$. Each prover invocation freshly samples $(c, b, \pi)$ via Section~\ref{sec:hidden-bits}, applies the trial proof above to the masked hidden string $b \oplus \rho$, and publishes $c$, the trial headers, and the Section~\ref{sec:hidden-bits} openings of the revealed positions (the verifier unmasks by XORing with $\rho$).

\subsection{Reuse lemma: simultaneous soundness and adaptive multi-use WI}\label{sec:reuse-lemma}

In binding mode we fix the matrices and errors before drawing one mask for all $2^w+1$ completions. In hiding mode we fix the public string, bound each witness change and average only after summing. Conditioning on $z$ serves only the analysis; no party receives it.

\begin{lemma}[Simultaneous soundness and reusable WI]\label{lem:reuse}
For $\Gamma = (A, B_1, \dots, B_\ell, v_1, \dots, v_\ell, \rho)$ and $N = n^{20}$:
\begin{enumerate}
\item \emph{Simultaneous binding soundness.} In binding mode, except with probability at most $2e^{-2n}$ over setup coins, no false $N$-vertex directed graph admits an accepting proof under $\Gamma$ (simultaneously over all false graphs, all commitments $c \in \Zq^n \cup \{\bot\}$, and unboundedly many repeated or overlapping proofs).
\item \emph{Reusable adaptive statistical WI.} In hiding mode, for every fixed $\gamma = (F, v, \rho)$ there is an explicit scalar $\epsilon(\gamma)$ with $\mathbb{E}_{\Gamma_{\mathrm{hid}}}[\epsilon(\Gamma)] = \negl(n)$ such that for every $N$-vertex graph $X$ and every two valid Hamiltonian cycles $a, a'$ of $X$,
\[
  \Delta\bigl(\Prove_\gamma(X, a),\; \Prove_\gamma(X, a')\bigr) \le \epsilon(\gamma).
\]
Consequently, any quantum adversary making up to $M = \poly(n)$ adaptively chosen classical prover queries with valid witness pairs (using fresh prover coins per query under the single shared $\Gamma$) has distinguishing advantage at most $M\,\mathbb{E}_{\Gamma_{\mathrm{hid}}}[\epsilon(\Gamma)] = \negl(n)$, where $M$ never enters $\Gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{1. Binding.} Fix the matrices and bounded-error secrets $(s_i, e_i)$ before sampling the independent uniform mask $\rho$. As shown in Section~\ref{sec:hidden-bits}, these determine at most $q^n + 1 = 2^w + 1$ fixed completed $\ell$-bit strings (one per $c \in \Zq^n$ plus all-zero for $\bot$), and every valid opening must agree with its completion. For each fixed completed string, XORing with $\rho$ yields $\ell$ independent fair bits, so it fails to contain a usable trial with probability at most $\exp(-(w + 2n + 2))$. By a union bound over all $2^w + 1$ completions (requiring no independence across completions), every completion simultaneously has a usable trial except with probability at most
\[
  (2^w + 1)\exp(-(w + 2n + 2)) \le 2e^{-2n}.
\]
On this good mask event, no false $N$-vertex graph can pass the usable trial for whichever commitment $c$ is submitted. Because the event depends solely on the setup coins, it governs all graphs and all verification queries simultaneously (including queries in quantum superposition).

\emph{2. Hiding.} Here it is the joint law of the openings, not the number of completions, that matters. For a fixed hiding-mode CRS $\gamma = (F, v, \rho)$, let $\Delta_\gamma$ denote the total variation distance between two pre-proof joint distributions (comprising all $n$ attempts and all openings, defined \emph{before} choosing any graph or witness): (1) the real bounded sampler of Section~\ref{sec:hidden-bits}, and (2) the ideal independent-residue law of Section~\ref{sec:hidden-bits} (ideal marginal $z$, independent uniform residues $u_i$, and conditional openings given $(F, v_i, z, u_i)$). Averaging conditional distances over $\Gamma_{\mathrm{hid}}$ yields
\[
  \mathbb{E}_{\Gamma_{\mathrm{hid}}}[\Delta_\Gamma]
  \le n\left(\varepsilon_{\mathrm{samp}} + \varepsilon_{\mathrm{bases}} + \frac{\ell}{2}\sqrt{q(2^{n-t} + \varepsilon_{\mathrm{parity}})}\right)
  = \negl(n),
\]
where $\varepsilon_{\mathrm{samp}}$ is the bounded-vs-ideal lattice sampler distance from Lemma~\ref{lem:short-coset}. Under distribution~(2) for fixed $\gamma$, fallback occurs with probability at most $(4\ell g/q)^n$; conditional on success, the masked bits are independent fair coins independent of $(z, \text{attempt index})$, and conditional openings depend only on their own bit and shared data, rendering the ideal-rotation cycle proof completely independent of the witness cycle. Charging the bounded rotation error $H_0 2^{-n}$ across all $H_0$ trials and using the triangle inequality across both witnesses $a, a'$ gives the uniform bound
\[
  \Delta\bigl(\Prove_\gamma(X, a),\; \Prove_\gamma(X, a')\bigr)
  \le \epsilon(\gamma) := 2\bigl(\Delta_\gamma + (4\ell g/q)^n + H_0 2^{-n}\bigr),
\]
with $\mathbb{E}_{\Gamma_{\mathrm{hid}}}[\epsilon(\Gamma)] = \negl(n)$. For up to $M$ adaptive classical calls, condition on $\gamma$ and replace responses one call at a time: in hybrid $j$, the classical history and conditional quantum state prior to call $j$ coincide on both sides, the $j$-th response uses fresh prover randomness independent of the caller's quantum workspace given $(X_j, a_j, a_j', \gamma)$, and coupling the response distributions costs at most $\epsilon(\gamma)$. Summing over $M$ calls and averaging over $\Gamma_{\mathrm{hid}}$ yields total distance at most $M\,\mathbb{E}_{\Gamma_{\mathrm{hid}}}[\epsilon(\Gamma)]$.
\end{proof}

\subsection{Statistically binding bit commitments, suffix-free hashing, and strong one-time signatures}\label{sec:comm-ots}

\paragraph{Reusable statistically binding bit commitments.}
Publish a uniform matrix $A_c \in \Zq^{n \times 6n}$ and an independent uniform row $r_c^t \in \Zq^{1 \times 6n}$. Commit to a bit $b \in \{0,1\}$ by $C = s^t A_c + e^t + b r_c^t \pmod q$ with fresh uniform $s \in \Zq^n$ and bounded errors $e \in [-n^2, n^2]^{6n}$, opening via $(b, s, e)$ with $\|e\|_\infty \le n^2$. A commitment admits valid openings to both $0$ and $1$ only if $r_c^t$ lies in the difference set of $\{s^t A_c + e^t \bmod q\}$, which has cardinality at most $(q^n (2n^2+1)^{6n})^2$. Over random $r_c^t \in \Zq^{6n}$, double opening occurs anywhere under $(A_c, r_c)$ with probability at most $q^{-4n}(2n^2+1)^{12n}$ (negligible since $12n\log_2(2n^2+1) < w$ and $q^n = 2^w$), giving simultaneous statistical binding across arbitrary numbers of commitments. Computational hiding under plain decision-LWE follows by replacing $s^t A_c + e^t$ with uniform, shifting by $r_c^t$, and reversing, extending to adaptive classical bit choices via the hybrid telescope.

\paragraph{Collision-resistant suffix-free hashing for arbitrary finite payloads.}
Publish an independent uniform matrix $A_s \in \Zq^{n \times 2w}$ and define the compression function $f(x) = A_s x \bmod q$ mapping $\{0,1\}^{2w}$ to $\{0,1\}^w$. Under plain decision-LWE, no quantum polynomial-time algorithm finds distinct classical $x \ne x' \in \{0,1\}^{2w}$ with $f(x) = f(x')$ with nonnegligible probability: embed an LWE challenge matrix $A_s$ with response $v^t$, ignore $v^t$ until a valid collision $(x, x')$ is returned, and accept iff $v^t(x - x') \pmod q$ has circular magnitude at most $2w n^2$. Since $x - x' \in \{-1, 0, 1\}^{2w}$ has a nonzero unit entry, $v^t(x - x')$ is uniform over $\Zq$ for a uniform response (accepting with conditional probability at most $(4wn^2 + 1)/q < 1/2$), whereas for an LWE response $v^t = s^t A_s + e^t$ we have $v^t(x - x') = e^t(x - x')$ of magnitude at most $2w n^2$ deterministically under bounded errors (and except for negligible tail under ideal Gaussian errors), producing a nonnegligible LWE distinguishing gap proportional to the collision probability.

To hash an arbitrary finite bit string $a = a_1 \cdots a_j \in \{0,1\}^*$ with no length cap, define the suffix-free block sequence
\[
  B(a) = \bigl(0^w,\; 1\,0^{w-2}a_1,\; \dots,\; 1\,0^{w-2}a_j\bigr) \in (\{0,1\}^w)^{j+1},
\]
and iterate $h_r = f(h_{r-1} \concat B_r)$ starting from $h_0 = 0^w$, outputting the final $w$-bit digest $H_{A_s}(a) = h_{j+1}$. Because the unique all-zero block appears solely at the front, no $B(a)$ is a suffix of any distinct $B(a')$ (including $a = \epsilon$). Comparing compression inputs backwards from the final step guarantees that any two distinct payloads with equal digest yield an explicit collision of $f$, with fixed digest and key sizes independent of payload length.

\paragraph{Strong one-time signature.}
Generate a signing key consisting of $2w$ independent uniform strings $\mathrm{sk}_{i,b} \in \{0,1\}^{2w}$ ($1 \le i \le w$, $b \in \{0,1\}$) and set the verification key to the $2w$ images $v_{i,b} = f(\mathrm{sk}_{i,b}) \in \{0,1\}^w$ (total length $2w^2$ bits). To sign any finite payload $a \in \{0,1\}^*$, compute $h = H_{A_s}(a) \in \{0,1\}^w$ and output $(\mathrm{sk}_{i, h_i})_{i=1}^w$. Verification checks canonical lengths and every image equation $f(\mathrm{sig}_i) = v_{i, h_i}$.

Under plain decision-LWE, this scheme is strongly one-time unforgeable against quantum polynomial-time algorithms making at most one \emph{classical} signing query (adaptively chosen) while freely evaluating verification in quantum superposition: a forgery on a fresh payload with identical digest yields a collision of $H_{A_s}$ (hence $f$); a forgery with a different digest or a different signature on the same payload produces a preimage $\sigma' \in \{0,1\}^{2w}$ at some slot $(i, b)$ that is either different from the released secret (giving a direct collision of $f$) or at an unrevealed slot. For any unrevealed slot, conditioning on $A_s$ and all other secrets lets a simulation answer any signing query avoiding that slot using only the image $v_{i,b}$; summing over all $2^w$ images and $2^{2w}$ preimages shows the probability of outputting the exact hidden original preimage is at most $2^w / 2^{2w} = 2^{-w}$ per slot, hence at most $2w \cdot 2^{-w}$ by a union bound (including the zero-query case). Otherwise the reduction knows the original preimage and extracts a collision of $f$.

\section{A Reusable Proof for a Path of Arbitrary Length}\label{sec:path-proof}

\subsection{Piecewise generative equations}\label{sec:piecewise}

Consistency across cores differs from consistency along a path. The two cores use independent garbling coins; a label in core~$0$ need not match a label in core~$1$. Across the two cores, only the terminal plaintext bit $m$ must agree, whereas along each core every stage must share the complete pair of input labels (both active and inactive) with the preceding stage.

For an address $x = b_1 \cdots b_d \in \{0,1\}^d$, write $a \in \{0,1\}$ for the core side, $P^a$ for its public generator matrix, and $P_\epsilon^a$ for its root local public key. Let $Y_j^a$ denote the public part of garbling $j$ (tables, selected constant labels, and output decoders), and let $U^a$ denote the initial root input-label vector sent in the clear. Define the \emph{private} table of both input labels at stage $j$ as
\[
  L_j^a = \bigl(L_{j,i,v}^a : 1 \le i \le p,\; v \in \{0,1\}\bigr) \in \{0,1\}^{\beta_L},
  \qquad
  \beta_L = 2p(K + 1).
\]
For each stage $j \in \{0, \dots, d\}$ and side $a \in \{0,1\}$, let $r_j^a$ collect all garbling coins and hardwired local-encryption tapes of that stage (using disjoint fixed-size tapes). Define three deterministic Boolean maps using the exact garbler of Section~\ref{sec:garbling}:
\begin{itemize}
\item $T(P, m, r)$: form the terminal circuit of Section~\ref{sec:cpa-scheme} with message $m$ and local encryption coins hardwired as constants, garble it using $P$, and output $(L, Y)$.
\item $E(P, b, L', r)$: form the edge circuit of Section~\ref{sec:cpa-scheme} encrypting every bit of $L'_{i,v}$ under local index $(b, i, v)$ on the variable $p$-bit local public-key input, garble it using $P$, and output $(L, Y)$.
\item $I(P_\epsilon, L)$: select $L_{i, P_\epsilon[i]}$ for each $i = 1, \dots, p$ and return the selected vector.
\end{itemize}
In $T$ and $E$, the local public key is the variable input to the garbled circuit, so an encryptor evaluates $T, E, I$ using only public parameters without knowing deeper tree nodes. A pair of core ciphertexts satisfies the consistency relation for address $x = b_1\cdots b_d$ iff there exist a shared bit $m \in \{0,1\}$, label tables $\{L_j^a\}$, and tapes $\{r_j^a\}$ satisfying
\begin{equation}\label{eq:piece-eqs}
\begin{aligned}
  (L_d^a, Y_d^a) &= T(P^a, m, r_d^a) && (a \in \{0,1\}), \\
  (L_j^a, Y_j^a) &= E(P^a, b_{j+1}, L_{j+1}^a, r_j^a) && (a \in \{0,1\},\; 0 \le j < d), \\
  U^a &= I(P_\epsilon^a, L_0^a) && (a \in \{0,1\}),
\end{aligned}
\end{equation}
where public $(Y_j^a, U^a)$ agree bit for bit with the parsed ciphertexts. (When $d = 0$, no edge equations occur and $T$ and $I$ directly share $L_0^a$.) Honest encryption records a witness of~\eqref{eq:piece-eqs} while computing stages backwards. Conversely, given any solution to~\eqref{eq:piece-eqs}, backwards induction from $j = d$ down to $j = 0$ shows that concatenating the tapes $\{r_j^a\}$ produces honest Section~\ref{sec:cpa-scheme} encryptions of the same bit $m$ in both cores at address $x$, for \emph{every} finite path $x$ and every tape (including any fallback or unused coin bits).

Fix one canonical Boolean circuit template for each of $T$, $E$, and $I$ (combining both sides per stage, with public bits supplied as constrained wires and hardwired inner encryption coins treated as outer witness wires). Each template topology depends solely on $\lambda$, and only the single address bit $b_{j+1}$ enters the $j$-th edge template (read directly by the verifier from $x$). Instantiating $d$ edge templates and one terminal template (adjoining the initial selection tests $I$ to stage~$0$) yields $d + 1$ fixed-size pieces. (In the component convention $d = \lambda h$, consecutive blocks of $\lambda$ edges may be grouped into $h$ component pieces plus one terminal piece.)

\subsection{One fixed gate relation and deterministic wiring}\label{sec:gate-relation}

We use bit commitments and a proof per gate, adapting the encrypted-wire and NAND-check pattern of Groth, Ostrovsky, and Sahai~\cite{GOS06}. Sharing commitments across piece boundaries lets every gate use the same relation, independent of depth.

At setup, commit bitwise via Section~\ref{sec:comm-ots} to all $2w^2$ bits of an escape verification key $v_* \in \{0,1\}^{2w^2}$, publishing the commitment vector $D = (D_1, \dots, D_{2w^2})$ while keeping its openings $o = (o_1, \dots, o_{2w^2})$ absent from real proving. For a ciphertext tag $v \in \{0,1\}^{2w^2}$, a proof of~\eqref{eq:piece-eqs} proceeds as follows:
\begin{enumerate}
\item \emph{Wire commitments with shared boundary bundles.} Each logical wire of the instantiated templates receives one fresh Section~\ref{sec:comm-ots} bit commitment. In particular, the committed output bundle for label table $L_j^a$ ($0 \le j \le d$) also serves at every occurrence of $L_j^a$ as an input to the preceding edge piece $j - 1$ (or to the initial selector $I$ when $j = 0$), with \emph{one} commitment vector for the whole bundle. One commitment also binds the terminal message wire $m$ across both cores. Repeated public inputs may be constrained to their public values separately at each occurrence.
\item \emph{Deterministic verifier-derived constraints.} Every gate has fan-in at most $2$. The verifier deterministically enumerates all gate constraints in canonical topological order from $\lambda$ and $x$, expressing each constraint (gate, constant, equality, or public-bit check) by an $8$-bit truth table $\theta : \{0,1\}^3 \to \{0,1\}$ on three incident wires (repeating the first wire in unused slots) and selecting the corresponding three commitments $(C_1, C_2, C_3)$ by position alone.
\item \emph{Single fixed local gate proof.} For every constraint tuple, with public statement $(A_c, r_c, D, v, \theta, C_1, C_2, C_3)$, prove the \emph{same} fixed-size Boolean disjunction
\begin{equation}\label{eq:gate-rel}
  \left[\; \bigwedge_{i=1}^3 \Open(C_i, z_i, u_i) \;\land\; \theta(z_1, z_2, z_3) = 1 \;\right]
  \;\lor\;
  \left[\; \bigwedge_{\nu=1}^{2w^2} \Open(D_\nu, v_\nu, o_\nu) \;\right],
\end{equation}
where $\Open$ checks canonical encoding, norm bound $\|e\|_\infty \le n^2$, and the Section~\ref{sec:comm-ots} commitment equation. The private witnesses for the two disjuncts occupy disjoint input wires (padded with zeros on the unused branch). Convert~\eqref{eq:gate-rel} into an $N$-vertex directed graph via Section~\ref{sec:hb-proof} and produce one cycle proof using the single CRS $\Gamma$ and fresh prover randomness. The real prover satisfies the left disjunct using the wire openings; given the escape openings $o$ and $v = v_*$, the simulator satisfies the right disjunct on every constraint (even with all wire commitments set to zero and arbitrary well-formed cores).
\end{enumerate}

Serialize the $2\beta_L$ boundary-bundle commitments per stage in increasing $j$, side, position, value, and bit order, place the shared message commitment once, and follow with all remaining wire commitments and gate proofs in canonical template and topological order. No wire indices, pointers, graphs, gate tables, or depth-dependent counters are transmitted; the verifier derives all incidence relations from $(\lambda, x)$ and positional indexing alone, so no wire name requires $\log d$ bits.

\paragraph{Local circuit and hidden-bit budget.}
Although the number of gates in~\eqref{eq:piece-eqs} grows linearly with $d$, each \emph{individual} circuit~\eqref{eq:gate-rel} checks only $2w^2 + 3$ bit-commitment openings plus one $3$-bit truth-table lookup. One opening check multiplies and adds $6n^2$ pairs of $k$-bit integers modulo $2^k$ and checks centered error bounds and equality across $6n$ coordinates: schoolbook multiplication uses at most $k$ shifted rows of $k$ bit products, ripple addition uses at most $20$ binary gates per bit, and range/equality tests use at most $100k$ gates per coordinate, so $10^4 n^2 (k+1)^2$ gates and inputs suffice per opening. Adding seven $2$-to-$1$ multiplexers for $\theta$ and final conjunctions/disjunction gives at most
\[
  (2w^2 + 3)\bigl(10^4 n^2 (k+1)^2 + 10\bigr) + 100 < n^{14}
\]
gates and inputs for~\eqref{eq:gate-rel}. Thus the Section~\ref{sec:hb-proof} graph budget applies. With $N = n^{20}$, $R < 16N^2$, $RJ < 256N^5$, and $b_{\mathrm{cell}} \le n^2$, we have
\[
  4 \le \ell = 2N(RJ+1)(w+2n+2)\,RJ\,b_{\mathrm{cell}} < 263168\, n^{224} < n^{300},
\]
within the Section~\ref{sec:hidden-bits} bound $\ell \le n^{300}$. The verifier handles $\Gamma$, graph verification and the outer piece templates outside~\eqref{eq:gate-rel}.

\subsection{Simultaneous soundness across all paths, tags, and widths}\label{sec:sim-soundness}

\begin{lemma}[Simultaneous statistical soundness]\label{lem:sim-soundness}
Suppose setup generates a binding-mode $\Gamma$, bit-commitment parameters $(A_c, r_c)$, and $D$ honestly committed to $v_*$. Except with probability at most
\[
  \delta_{\mathrm{bad}} := q^{-4n}(2n^2+1)^{12n} + 2e^{-2n} < 2^{-2\lambda}
\]
over the setup coins of $(A_c, r_c, \Gamma)$, the following holds \emph{simultaneously} for every finite path $x \in \{0,1\}^*$, every pair of syntactically valid core ciphertexts $(c_0, c_1)$, every proof $\pi$, and every tag $v \ne v_*$: if verification accepts $(x, v, c_0, c_1, \pi)$, then there exist a single message bit $m \in \{0,1\}$ and honest core encryption tapes producing $c_0$ and $c_1$ as encryptions of $m$ under $x$.
\end{lemma}

\begin{proof}
By Section~\ref{sec:comm-ots} and Lemma~\ref{lem:reuse}(1), simultaneous bit-commitment binding under $(A_c, r_c)$ and the good mask event for binding-mode $\Gamma$ hold jointly except with probability at most $\delta_{\mathrm{bad}} < 2^{-2\lambda}$ (as $12n\log_2(2n^2+1) < w$, $q^n = 2^w$, and $n \ge \max(2^{20}, \lambda)$). Fix any such good setup.

Let $(x, v, c_0, c_1, \pi)$ be any accepted tuple with $v \ne v_*$. Because $v$ differs from $v_*$ in at least one coordinate $\nu$, simultaneous binding of $D_\nu$ rules out any valid opening of $D_\nu$ to $v_\nu$, falsifying the right disjunct of~\eqref{eq:gate-rel} in every constraint. Since $\Gamma$ lies in the good mask event, Lemma~\ref{lem:reuse}(1) implies every accepted gate proof certifies a true instance of~\eqref{eq:gate-rel}, so the left disjunct holds for every constraint. By simultaneous binding of $(A_c, r_c)$, each committed logical wire appearing in any constraint has a \emph{unique} openable bit value (even across repeated occurrences in adjacent templates); assigning that unique bit to each used wire defines a single global Boolean assignment satisfying every gate, boundary-bundle equality, shared message wire, and public input constraint. Section~\ref{sec:piecewise} then yields honest encryption tapes for $c_0$ and $c_1$ encrypting the same bit $m$ under $x$. The only failure event we charge is a property of setup, before any path is chosen.
\end{proof}

\subsection{Switching the challenge proof to the escape witness}\label{sec:switch-proof}

Suppose $D$ is committed to the challenge tag $v_*$ with openings $o$ known to the reduction, and both honest core tapes for the challenge ciphertext are initially available. Against any surrounding quantum polynomial-time experiment (running the caller, key releases, and the coherent decryption oracle), replacing an honest challenge proof of~\eqref{eq:piece-eqs} with an escape proof committing to zeros on all logical wires and using $o$ in every instance of~\eqref{eq:gate-rel} is computationally indistinguishable in four steps:
\begin{enumerate}
\item \emph{Binding to hiding.} Switch the single CRS $\Gamma$ from binding mode to hiding mode row by row via Section~\ref{sec:hidden-bits}, simulating the full interaction with the current public $\Gamma$ (proving and verifying never use mode secrets).
\item \emph{Switch witnesses via reusable WI.} Keeping all logical wire commitments at their honest values, replace the left-branch openings in every challenge constraint~\eqref{eq:gate-rel} with the right-branch escape openings $o$. Both witnesses are valid in every constraint (including shared boundary bundles). By Lemma~\ref{lem:reuse}(2), if $M = \poly(\lambda)$ bounds the total number of challenge gate constraints for the fixed caller, this changes any distinguishing probability by at most $M\,\mathbb{E}_{\Gamma_{\mathrm{hid}}}[\epsilon(\Gamma)] = \negl(\lambda)$, even given pre-challenge quantum information depending on $\Gamma$.
\item \emph{Zero out logical wire commitments.} Using only $o$ in~\eqref{eq:gate-rel}, replace each logical wire commitment once (in canonical serialization order, padding absent steps) by a fresh commitment to $0$ via Section~\ref{sec:comm-ots}. Because the reduction knows all intended bits and never opens wire commitments while proving with $o$, it plugs each challenge commitment row into every incidence of that wire and produces the updated escape proof and signature (even public-input wire commitments become commitments to $0$).
\item \emph{Hiding to binding.} Restore $\Gamma$ to binding mode via the reverse row telescope.
\end{enumerate}
The resulting challenge escape proof uses neither the challenge plaintext nor either core's encryption tapes---only $(c_0, c_1, v_*, o)$ and public parameters. No reasoning about equivalence of decryption cores occurs during hiding or mixed CRS modes.

\section{\texorpdfstring{F\kern.06em ull}{Full} Scheme, Coherent \texorpdfstring{$\mathrm{qCCA2}$}{qCCA2} Security, and Exact Depth Scaling}\label{sec:full-scheme}

The real decryptor uses the first core. The proof of Theorem~\ref{thm:main} must explain when the second can take its place, even inside a superposition.

\begin{itemize}
\item $\Setup(1^\lambda)$: Independently run two instances of Section~\ref{sec:cpa-scheme} core setup, obtaining $(P^0, P_\epsilon^0)$ and $(P^1, P_\epsilon^1)$ with root seeds $(K_0, K_1)$. Independently sample the signature compression matrix $A_s \in \Zq^{n \times 2w}$, bit-commitment parameters $(A_c, r_c)$, and one binding-mode proof reference string $\Gamma$. Generate a fresh one-time signature key pair under $A_s$, commit bitwise to its $2w^2$-bit verification key in $D$ via Section~\ref{sec:comm-ots}, and discard that signature key pair and its openings. Publish
\[
  \mpk = \bigl(P^0, P_\epsilon^0, P^1, P_\epsilon^1, A_s, A_c, r_c, D, \Gamma\bigr),
  \qquad
  \msk = (K_0, K_1).
\]
All parameters depend on $\lambda$ alone.
\item $\mathsf{KeyGen}(\mpk, \msk, x)$ and $\mathsf{Delegate}(\mpk, sk_x, y)$: Run both Section~\ref{sec:cpa-scheme} core algorithms componentwise on the same address $x$ (storing one copy of $x$, omitting proper ancestors' seeds and terminal keys). Both algorithms are deterministic given $\mpk$.
\item $\mathsf{Enc}(\mpk, x, m)$: Generate a fresh Section~\ref{sec:comm-ots} one-time signature key pair $(\mathrm{svk} = v, \mathrm{ssk})$ under $A_s$. Encrypt $m$ under $x$ independently in core~$0$ and core~$1$ to obtain $(c_0, c_1)$ together with a witness for~\eqref{eq:piece-eqs}. Generate the real Section~\ref{sec:path-proof} proof $\pi$ under tag $v$. Form the payload
\[
  \payload = 1^{|x|} 0 \, x \concat v \concat c_0 \concat c_1 \concat \pi,
\]
compute $\sig = \mathsf{Sign}(\mathrm{ssk}, \payload)$ via Section~\ref{sec:comm-ots}, and output $c = v \concat c_0 \concat c_1 \concat \pi \concat \sig$.
\item $\Dec(\mpk, sk_x, c)$: Parse $c = v \concat c_0 \concat c_1 \concat \pi \concat \sig$ canonically according to $|x|$ and $\lambda$. Check the one-time signature $\sig$ under $v$ on $\payload$, and verify the full Section~\ref{sec:path-proof} proof $\pi$ for $(x, v, c_0, c_1)$. Return $\bot$ if any check fails; otherwise decrypt $c_0$ using core~$0$'s secret key inside $sk_x$. (The real decryption algorithm performs no tag filtering.)
\end{itemize}

\paragraph{Canonical encoding and pointwise perfect correctness.}
Each core ciphertext places its selected root labels first, followed by $d$ edge garblings in path order and the terminal garbling. In each gate proof, encode the shift commitment by a $1$-bit fallback flag plus $w$ bits (zeroed for $\bot$); encode each of the $H_0$ trials by a $1$-bit type flag plus zero-based slots for $N$ row indices, $N$ column indices, and the bijection $\tau$ in widths $\lceil\log_2 R\rceil, \lceil\log_2 J\rceil, \lceil\log_2 N\rceil$ (zeroed for unusable trials); encode each of the $\ell$ hidden-bit positions by its unmasked bit and $t$ offset-encoded coordinates in $\lceil\log_2(2B+1)\rceil$ bits per coordinate. Zero the entire field for an unopened bit. For a revealed fallback bit require $0$ and an all-zero coordinate field denoting the empty opening, not an offset-encoded vector. Every parser enforces exact lengths, field ordering, integer bounds, and zero padding, rejecting trailing bits; hence $(\payload, \sig)$ determines the decoded pair $(x, c)$ injectively.

For every setup and every bounded encryption tape, equation~\eqref{eq:piece-eqs} holds, honest gate openings pass (including $\bot$ fallback), every trial proof is complete, the signature verifies, and Section~\ref{sec:cpa-scheme} ensures both cores decrypt to $m$ for all direct and delegated keys at every finite depth $d$. Correctness is therefore $100\%$ pointwise, even on exceptional setups outside the soundness event.

\subsection{Real decryption versus tag-filtered decryption}\label{sec:tag-filter}

Fix $b \in \{0,1\}$. We can draw both the setup signing pair (whose tag is committed in $D$) and the challenge signing pair before publishing $\mpk$. They are independent given $A_s$, and we use the latter only to sign the challenge. We switch $D$ bitwise to the challenge verification key $v_*$ by Section~\ref{sec:comm-ots}, at total hiding cost $\kappa_D$. Proofs still use honest witnesses and decryption uses actual keys.

We now change~\eqref{eq:dec-oracle} in both phases to return $\bot$ on every basis input $(x, c)$ with parsed tag $v_*$, leaving the other answers unchanged.

\begin{lemma}[Tag filtering under coherent queries]\label{lem:tag-filter}
Let $Q_d = \poly(\lambda)$ bound the caller's quantum decryption queries (padded with inert queries to a power of two). Replacing real coherent decryption with $v_*$-filtered coherent decryption changes the adversary's final acceptance probability by at most $4 Q_d \sqrt{\varepsilon_{\mathrm{ots}}}$, where $\varepsilon_{\mathrm{ots}}$ is the strong one-time forgery probability of a uniform quantum polynomial-time reduction making at most one classical signing query.
\end{lemma}

\begin{proof}
We compare the two executions in reverse query order so that the input to each switched call comes from the \emph{filtered} execution. For $i \in \{1, \dots, Q_d\}$ let $p_i$ be the mean squared amplitude at call $i$ on canonical inputs $(x, c)$ with tag $v_*$ and a valid one-time signature $\sig$ on $\payload$. After the challenge we omit $(x_*, c_*)$. We do not require $\pi$ to verify. In the purified computation we switch calls from $Q_d$ down to $1$. At step $i$ the oracles agree outside this subspace, including on $(x_*, c_*)$ after issuance, where both return $\bot$. Their difference has operator norm at most $2$. The final Euclidean distance is thus at most $2 \sum_{i=1}^{Q_d} \sqrt{p_i}$, with classical transcripts retained in orthogonal control registers. By Section~\ref{sec:tools} and Cauchy--Schwarz the final measurement probability changes by at most
\[
  4 \sum_{i=1}^{Q_d} \sqrt{p_i} \le 4 \sqrt{Q_d \sum_{i=1}^{Q_d} p_i}.
\]

To account for $\sum_i p_i$, a forger against the scheme of Section~\ref{sec:comm-ots} receives $(A_s, v_*)$ and generates both CPA roots, $(A_c, r_c)$, $\Gamma$ and $D = \mathsf{Com}(v_*)$ locally. It selects $i \gets [Q_d]$ uniformly and simulates the filtered run up to call $i$, asking for one classical signature exactly when the challenge precedes call $i$. The forger measures $(x, c)$ in the computational basis at call $i$, outputs $(\payload, \sig)$ on a marked outcome and stops. Before the challenge this is a zero-query forgery. Afterwards $(\payload,\sig)$ determines $(x,c)$ uniquely. Since $(x_*, c_*)$ is excluded, a marked outcome gives a fresh payload or a different signature on the challenge payload. This second case requires \emph{strong} unforgeability. The success probability is $\varepsilon_{\mathrm{ots}} = \frac{1}{Q_d}\sum_{i=1}^{Q_d} p_i$, giving $4\sqrt{Q_d \sum_i p_i} = 4 Q_d \sqrt{\varepsilon_{\mathrm{ots}}} = \negl(\lambda)$.
\end{proof}

\subsection{Exact equality of filtered decryption unitaries and CPA embeddings}\label{sec:filtered-equality}

With the $v_*$-filter active we use Section~\ref{sec:switch-proof} to move to the zero-wire escape proof with witness $o$. We know both roots throughout Section~\ref{sec:switch-proof} and sign each changed payload with the challenge key. Write $\kappa_{\mathrm{rows}}$ for the two CRS switches together, $M\mathbb{E}_{\Gamma_{\mathrm{hid}}}[\epsilon(\Gamma)]$ for reusable WI and $\kappa_W$ for hiding the wire commitments. We can now prove and sign without knowing either plaintext or encryption tape.

Fix setup and a classical history $\tau$, hence $D, v_*$ and whether $(x_*, c_*)$ is excluded. The function $\widetilde{D}_{a, \tau}(x, c)$ checks canonical encoding, exclusion of $(x_*, c_*)$ after issuance, the filter $v \ne v_*$, the signature and the proof of Section~\ref{sec:path-proof}. It returns $\bot$ on failure and otherwise decrypts core $a \in \{0,1\}$ with $\Key_a(x)$. At arbitrary finite register widths, $U_{\widetilde{D}_{a, \tau}}$ denotes the clean coherent XOR implementation of $\widetilde{D}_{a, \tau}$.

\begin{lemma}[Exact operator equality on good binding setups]\label{lem:exact-filtered-eq}
On every binding setup satisfying the simultaneous soundness event of Lemma~\ref{lem:sim-soundness} (which occurs with probability at least $1 - \delta_{\mathrm{bad}}$), for every history $\tau$, every finite register width, and every basis input $(x, c)$,
\[
  \widetilde{D}_{0,\tau}(x, c) = \widetilde{D}_{1,\tau}(x, c),
  \qquad\text{and hence}\qquad
  U_{\widetilde{D}_{0,\tau}} = U_{\widetilde{D}_{1,\tau}}
\]
as exact unitary operators (including when tensored with arbitrary entangled reference systems).
\end{lemma}

\begin{proof}
Malformed inputs, excluded challenge pairs, tags $v = v_*$ and failed signature or proof checks give $\bot$ under both $\widetilde{D}_{0,\tau}$ and $\widetilde{D}_{1,\tau}$. Every other $(x, c)$ has $v \ne v_*$ and an accepting proof $\pi$. By Lemma~\ref{lem:sim-soundness}, $c_0$ and $c_1$ honestly encrypt the same bit $m$ under $x$. Pointwise correctness (Section~\ref{sec:cpa-scheme}) makes cores $0$ and $1$ return $m$. By linearity $U_{\widetilde{D}_{0,\tau}} = U_{\widetilde{D}_{1,\tau}}$.
\end{proof}

\paragraph{Hybrids and combined security bound.}
The $v_*$-filter, escape witness and proving procedure stay fixed throughout Table~\ref{tab:cca-hybrids}. An answering-core switch leaves the public challenge intact. A plaintext switch can change the cores, so we generate the zero-wire proof for the actual pair and sign that payload rather than reuse the proof bytes.

\begin{itemize}
\item \emph{Oracle switches ($H_1 \to H_2$ and $H_3 \to H_4$).} Lemma~\ref{lem:exact-filtered-eq} covers all queries and widths on each good binding setup. Averaging over setups without conditioning on challenge legality costs at most $\delta_{\mathrm{bad}}$ per switch in acceptance probability, hence $2\delta_{\mathrm{bad}}$ in total.
\item \emph{Core CPA embeddings ($H_2 \to H_3$ and $H_4 \to H_5$).} In $H_2 \to H_3$ we use Lemma~\ref{lem:cpa-core} for core~$0$, asking for $(m_b, 0)$ at $x_*$. We generate core~$1$'s root $K_1$, $(A_s, A_c, r_c, \Gamma)$ and $(v_*, D, o)$ locally. On legal classical releases we forward $x$ to core~$0$'s challenger and derive core~$1$'s key from $K_1$, deferring handles until release.

Decryption, in contrast, is entirely local. We reversibly check syntax, filter, signature and proof, derive $\Key_1(x)$ from $K_1$, decrypt $c_1$, XOR the result and uncompute all workspace. This makes \emph{zero} extraction queries to core~$0$'s challenger. We pair core~$0$'s challenge with a local core~$1$ encryption of $m_b$, produce the zero-wire proof using $o$ and sign with the challenge signing key. Thus $|H_2 - H_3| \le \kappa_0 = \negl(\lambda)$. Embedding core~$1$ in $H_4 \to H_5$ and answering from $K_0$ gives $|H_4 - H_5| \le \kappa_1 = \negl(\lambda)$.
\end{itemize}

Because $H_5$ encrypts $(0, 0)$ and its probability $p_{\mathrm{end}}$ is independent of $b$, the real acceptance probability $p_b$ satisfies
\begin{equation}\label{eq:combined-bound}
  |p_b - p_{\mathrm{end}}|
  \le \kappa_D + 4 Q_d \sqrt{\varepsilon_{\mathrm{ots}}}
  + \kappa_{\mathrm{rows}} + M\,\mathbb{E}_{\Gamma_{\mathrm{hid}}}[\epsilon(\Gamma)]
  + \kappa_W + 2\delta_{\mathrm{bad}} + \kappa_0 + \kappa_1.
\end{equation}
Sections~\ref{sec:tools}\kern.1em--\kern.1em\ref{sec:path-proof} and Lemma~\ref{lem:tag-filter} bound each term by a negligible quantity. The soundness cost is independent of register dimension. Summing~\eqref{eq:combined-bound} for $b = 0$ and $b = 1$ gives $|p_0 - p_1| = \negl(\lambda)$ and proves Theorem~\ref{thm:main}.

\begin{remark}[Distinction from general quantum simulation-soundness~\cite{ACEMV23}]\label{rem:qss}
Abdolmaleki, Chevalier, Ebrahimi, Malavolta, and Vu~\cite{ACEMV23} (journal version, Def.~4, Construction~4, Thm.~3) allow coherent simulator queries. Their $\mathrm{qIND}$-$\mathrm{qCCA2}$ construction uses two schemes with different CPA requirements, an invertible pseudorandom function and a quantum simulation-sound NIZK. Here the escape branch is confined to tag $v_*$ by~\eqref{eq:gate-rel}. Lemma~\ref{lem:tag-filter} removes $v_*$ computationally. With $v_*$ filtered, simultaneous statistical soundness for the fixed relation~\eqref{eq:gate-rel} gives $U_{\widetilde{D}_{0,\tau}} = U_{\widetilde{D}_{1,\tau}}$ on every good setup for all paths and widths (Lemma~\ref{lem:exact-filtered-eq}). In the classical adaptive HIBE-CCA2 combination of~\cite{GKR25} and~\cite{BCHK07} (\S6), one-time tags reject invalid decryption queries individually; here coherent superposition queries additionally require exact unitary agreement $U_{\widetilde{D}_{0,\tau}} = U_{\widetilde{D}_{1,\tau}}$ across all paths and widths (Lemma~\ref{lem:exact-filtered-eq}). We need neither coherent simulator access nor general simulation soundness.
\end{remark}

\subsection{Exact affine dependence on depth and implementation-dependent coefficients}\label{sec:depth-scaling}

Count lengths in bits with $\lambda$ implicit. Let $N, R, J, b_{\mathrm{cell}}, H_0, \ell, t, B$ be as in Sections~\ref{sec:reusable-crs}\kern.1em--\kern.1em\ref{sec:path-proof}, and write $s(b) = \lceil\log_2(2b + 1)\rceil$ for the width of offset-encoded integers in $[-b, b]$. The bit lengths of the single CRS, one local gate proof, and one local IBE key are
\begin{equation}\label{eq:exact-fixed-sizes}
\begin{aligned}
  |\Gamma| &= (n + \ell)tk + \ell, \\
  p_{\mathrm{gate}} &= 1 + w + H_0\!\left[1 + N\bigl(\lceil\log_2 R\rceil + \lceil\log_2 J\rceil + \lceil\log_2 N\rceil\bigr)\right]
    + \ell\bigl(1 + t\,s(B)\bigr), \\
  p_{\mathrm{loc}} &= (5 + a)w\,s(n^{16}),
\end{aligned}
\end{equation}
where $a = \lceil\log_2(4p + 1)\rceil$ is the local index width of Section~\ref{sec:local-ibe}. A single Section~\ref{sec:comm-ots} wire commitment occupies $6w$ bits. Collecting the two core root public keys, generator matrices, $A_s$, $(A_c, r_c)$, $D$, and $\Gamma$ yields
\begin{equation}\label{eq:master-sizes}
  |\mpk| = 2(p + 6nw) + 2w^2 + 6(n+1)w + 12w^3 + |\Gamma|,
  \qquad
  |\msk| = 2K = 4w.
\end{equation}
The $4w$ secret bits count only the two root seeds; public matrices belong to $\mpk$. A user secret key at bit depth $d$ stores the canonical encoded address ($2d + 1$ bits), two subtree seeds, two terminal local keys, and two chains of $d$ edge bundles (each bundle storing $p$ selecting bits and $p$ local keys), giving the exact bit length
\begin{equation}\label{eq:sk-size}
  |sk_x| = 2d + 1 + 2\bigl[K + p_{\mathrm{loc}} + d p(1 + p_{\mathrm{loc}})\bigr].
\end{equation}

For the garbled templates and wire/gate counts, fix any canonical deterministic Boolean circuit compiler (for example, unrolling the uniform polynomial-time Turing machines of Section~\ref{sec:tools} over the fixed fan-in-$2$ basis $\{\mathrm{AND}, \mathrm{XOR}, 1\}$) to compile the fixed depth-independent maps $T$, $E$, and $I$ of Section~\ref{sec:piecewise}. This choice fixes six \emph{implementation-dependent polynomial coefficients}---each a function of $\lambda$ alone, completely independent of depth $d$:
\begin{itemize}
\item $Y_T(\lambda)$ and $Y_E(\lambda)$: the public bit lengths of a single terminal garbling and a single edge garbling (for instance, $4(K+1)$ bits per binary gate, $K+1$ per active constant wire, and $1$ decoding bit per output wire);
\item $W_0(\lambda)$ and $G_0(\lambda)$: the counts of distinct committed wires and local constraints in the combined two-side terminal templates (sharing $m$) together with the two initial selection templates $I$ (counting the initial label bundles once);
\item $W_E(\lambda)$ and $G_E(\lambda)$: the counts of additional committed wires and constraints contributed by one two-side edge piece (including its newly generated label bundles and excluding its already counted next-stage bundles, with public-bit checks counted per occurrence).
\end{itemize}
Because the verifier derives the topologies of $T$, $E$, and $I$ solely from $\lambda$, the proof and full ciphertext bit lengths at bit depth $d$ obey the exact affine formulas
\begin{equation}\label{eq:ct-size}
\begin{aligned}
  |\pi| &= 6w\bigl(W_0(\lambda) + d\,W_E(\lambda)\bigr) + p_{\mathrm{gate}}\bigl(G_0(\lambda) + d\,G_E(\lambda)\bigr), \\
  |ct| &= 4w^2 + 2\bigl[p(K+1) + Y_T(\lambda) + d\,Y_E(\lambda)\bigr] + |\pi|,
\end{aligned}
\end{equation}
Here $4w^2$ counts the tag and signature. Suppressing $\lambda$ in the compiler coefficients, write $\pi_j=6wW_j+p_{\mathrm{gate}}G_j$ for $j\in\{0,E\}$. The fixed and marginal costs in bits are:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Object & Root & Each additional path bit \\
\midrule
User key & $1+2(K+p_{\mathrm{loc}})$ & $2+2p(1+p_{\mathrm{loc}})$ \\
Proof & $\pi_0$ & $\pi_E$ \\
Ciphertext & $4w^2+2[p(K+1)+Y_T]+\pi_0$ & $2Y_E+\pi_E$ \\
\bottomrule
\end{tabular}
\end{center}
For component paths $d=\lambda h$, every length scales as $(1+h)\poly(\lambda)$. No compiler choice changes the affine form of~\eqref{eq:ct-size}.

\paragraph{Cost of parallel messages.}
Already at $n = 2^{20}$ we have $k = 81{,}920$, $q = 2^{81920}$, $|\msk| = 4w = 343{,}597{,}383{,}680$ secret bits and $\log_2 |\Gamma| \approx 8972.59$ (floor $8972$). For any fixed polynomial length $\mu(\lambda)$, the $\mu(\lambda)$ copies of~\eqref{eq:piece-eqs} share roots but use independent tapes. One tag $v$ and one signature cover all $\mu(\lambda)$ ordered ciphertexts and proofs. Filtered equality holds componentwise on good setups. The CPA changes in Table~\ref{tab:cca-hybrids} telescope over $\mu(\lambda)$ bits, using the opposite root for coherent decryption and the same escape witness $o$ throughout. The challenge, key releases and the reduction's one permitted signing query are classical. We do not claim anonymity.

\section{Related Work and Reproducibility}\label{sec:sources}

\paragraph{Dependencies and scope.}
We adapt selective programming~\cite{ABB10e}, rather than delegate a fixed-dimensional basis~\cite{ABB10c}. Gaussian preimages~\cite{GPV08} and gadget trapdoors~\cite{MP12} motivate the basis and finite sampler proved here. Garbled paths~\cite{DG17}, indexed key release~\cite{GKR25} and classical expansion events~\cite{HKK23} motivate the core. We implement the sign and prove the tested-effect estimates rather than invoke singular value transformation~\cite{GSLW19} or polar decomposition~\cite{LMR20,QR21} as oracles.

Multiple proofs~\cite{FLS99}, LWE hidden bits~\cite{Wat24}, shifted multi-preimages~\cite{WWW25} and local wire checks~\cite{GOS06} supply context, not a reuse assumption. Neither double encryption~\cite{NY90} nor classical tag compilers~\cite{CHK04,BCHK07} (including the classical HIBE-CCA2 lift of~\cite{GKR25} and~\cite{BCHK07}, \S6) alone justify our oracle switch in the coherent setting of~\cite{BZ13} and~\cite{AM24}. Remark~\ref{rem:qss} distinguishes it from~\cite{ACEMV23}.

\paragraph{Finite reproducibility.}
The deterministic \texttt{verify.py} uses only the Python standard library, with no network access or file writes:
\begin{verbatim}
OMP_NUM_THREADS=1 python3 -I -B -W error verify.py
\end{verbatim}
The 15 groups test selected inequalities at seven inputs and symbolic affine lengths in Sections~\ref{sec:assumption-game}\kern.1em--\kern.1em\ref{sec:depth-scaling}, not compiled circuit counts. They check exact extraction and disclosure laws, gadget lifts, determinants, shifts, both selective signs, shared-shift openings, parity and guarded rounding. All splits of 127 paths and 432 toy bit encryptions are tested (maximum $|{\rm error}| = 39 < 16384$). Other checks cover two-input garblings and color flips, 162 clause graphs, exact cycle relabelings, shared-mask completions, all 512 $3 \times 3$ masks and adaptive WI.

The script checks suffix-free blocks and canonical parsing at widths $1 \dots 13$. Across 70 linked two-core traces through depth $65$, it rejects $2{,}032$ altered label wires. On 4{,}368 toy tapes the local and global output languages coincide. It also checks marked-event Gram and test identities, rational noncommuting polar maps, trace-moment budgets and filtered XOR on $640$ linked-path basis states before and after the challenge. These finite tests neither run the full parameters nor formally verify security. On good setups, equality of the filtered oracles follows from agreement on every basis input, not from sampling paths.

\subsection*{Lean~4 formalization}

A companion Lean~4.35.0 archive, \texttt{UnboundedDepthHIBEQuantumCCA2.tar.gz}, formalizes finite-model implications for all eleven numbered theorem and lemma environments in the manuscript (\texttt{main\_theorem} across $58$ modules and $31{,}693$ exported declarations, accompanied by finite non-vacuity and concrete checks). The development is explicitly partial: the finite-model reductions are proved, whereas construction equivalence, uniform QPT complexity bounds, the plain decision-LWE hardness assumption, and the full asymptotic security claim remain external. All modules compile under standard Lean~4 axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) and are independently checked by stock \texttt{nanoda\_bin~0.4.33} across two clean-room builds; exact source mappings, scope boundaries, and replay commands are recorded in \texttt{SCOPE.md} and \texttt{verification.json} inside the archive.

\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean~4 formalization, verification scripting, and manuscript preparation.

\end{document}